\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{euscript}
\usepackage[margin=26mm,headheight=15pt]{geometry}
\usepackage{microtype,needspace}
\usepackage[hidelinks]{hyperref}
\hypersetup{
 pdftitle={Abelian Kadison--Singer Algebras with Prescribed Spaces of Atoms},
 pdfauthor={Wei Yuan and ZiYi Ren},
 pdfsubject={Invariant subspace lattices of singly generated abelian Kadison--Singer algebras},
 pdfkeywords={Kadison--Singer algebra, double triangle, reflexive operator, invariant subspace, inverse limit}}

\newcommand{\Cb}{\mathbb{C}}

\newcommand{\FS}{\mathfrak{S}}

\newcommand{\Cla}{\mathcal{A}}
\newcommand{\Clb}{\mathcal{B}}
\newcommand{\Clc}{\mathcal{C}}
\newcommand{\Cld}{\mathcal{D}}
\newcommand{\Cle}{\mathcal{E}}
\newcommand{\Clf}{\mathcal{F}}
\newcommand{\Clg}{\mathcal{G}}
\newcommand{\Clh}{\mathcal{H}}
\newcommand{\Cli}{\mathcal{I}}
\newcommand{\Clj}{\mathcal{J}}

\newcommand{\Cll}{\mathcal{L}}
\newcommand{\Clm}{\mathcal{M}}
\newcommand{\Cln}{\mathcal{N}}

\newcommand{\Clp}{\mathcal{P}}

\newcommand{\Clr}{\mathcal{R}}
\newcommand{\Cls}{\mathcal{S}}

\newcommand{\Clu}{\mathcal{U}}

\newcommand{\Clx}{\mathcal{X}}

\newcommand{\Alg}{\operatorname{Alg}}
\newcommand{\Lat}{\operatorname{Lat}}

\DeclareMathOperator{\SOT}{SOT}
\DeclareMathOperator{\Wot}{WOT}

\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\Span}{Span}
\DeclareMathOperator{\ran}{Ran}

\DeclarePairedDelimiterX\braket[2]{\langle}{\rangle}{#1 \delimsize\vert #2}

\newcommand{\Df}{\mathsf D}
\newcommand{\rf}{\mathrm{ref}}
\newcommand{\hs}{\mathrm{aux}}
\DeclareMathOperator{\dist}{dist}

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]

\numberwithin{equation}{section}
\title{Abelian Kadison--Singer Algebras\\
with Prescribed Spaces of Atoms}

\author{%
  Wei Yuan and ZiYi Ren\\[.4em]
  \parbox{.78\textwidth}{\centering\small
    Institute of Mathematics, Academy of Mathematics and Systems Science,
    Chinese Academy of Sciences, Beijing, 100190, China}\\[.25em]
  \small
  \href{mailto:yuanwei.cn@gmail.com}{\texttt{yuanwei.cn@gmail.com}}\qquad
  \href{mailto:renziyi25@mails.ucas.ac.cn}{\texttt{renziyi25@mails.ucas.ac.cn}}%
}
\date{}
\begin{document}
\maketitle
\vspace{-2.2em}

\begin{abstract}
By modifying a recent construction by Claude of a bounded linear
operator with no nontrivial invariant subspaces, we construct abelian
Kadison--Singer algebras on a separable infinite-dimensional Hilbert
space, each generated by a reflexive quasinilpotent operator $T$.
In the simplest case, $\Lat T$ is a double triangle. More generally,
$\Lat T$ has height two, and its space of atoms in the strong operator
topology can be any compact metrizable zero-dimensional space with at
least three points.
\end{abstract}

\section{Introduction}\label{sec:intro}

Ge and Yuan~\cite{GY} introduced Kadison--Singer algebras as a
generalization of maximal triangular operator algebras. An algebra
$\Cla$ of bounded operators on a complex Hilbert space is
\emph{reflexive} if every bounded operator preserving all closed
$\Cla$-invariant subspaces belongs to $\Cla$. A \emph{Kadison--Singer
algebra} (KS-algebra) is a reflexive algebra that is maximal under
inclusion among reflexive algebras with the same diagonal
$\Delta(\Cla)=\Cla\cap\Cla^*$.

Wu and Yuan~\cite{WY} asked whether abelian KS-algebras exist beyond
the known examples in $M_2(\Cb)$. They showed that an abelian
KS-algebra on a space of dimension greater than two has no nontrivial
idempotents and ruled out singly generated examples in $M_n(\Cb)$
for $n\ge3$. Yuan~\cite{Yuan} subsequently proved that $M_n(\Cb)$
contains no abelian KS-algebra for $n\ge3$.

Claude~\cite{Claude} recently constructed a bounded operator on
$\ell^2$ with no nontrivial closed invariant subspaces.
This construction suggested looking for a reflexive operator $T$
whose invariant subspace lattice $\Lat T$ is a
\emph{double triangle}.
Such a lattice has exactly three nonzero proper members,
any two of which have zero intersection and dense sum.
The restriction of $T$ to each of the three would have no
nontrivial closed invariant subspaces.
Wu and Yuan's obstruction suggests why the third subspace matters.
The algebra preserving any two contains a non-trivial projection
in its diagonal.
For a reflexive $T$, requiring invariance of all three
would rule out nontrivial idempotents and yield an abelian
KS-algebra with scalar diagonal.

Our aim is to show how to adapt Claude's ``bottom-up'' construction
to produce abelian KS-algebras with prescribed spaces of atoms.
The three-point case gives the double triangle. To this end, we must
arrange the finite stages so that the nonzero proper invariant
subspaces of the limit operator $T$ form the prescribed space of
atoms. We must also ensure that the algebra preserving any three
distinct atoms equals the weak operator closure of the polynomials
in $T$.

The paper is organized as follows. Section~\ref{sec:obstruction}
gives a rank-one obstruction to reflexivity.
Sections~\ref{sec:finite} and~\ref{sec:hull} develop finite compression
tests and order conditions for applying them. Section~\ref{sec:realize}
uses these tools to realize ordered inverse limits of finite lattices,
determine when reflexive realizations with infinite-dimensional gaps
exist, and compute reflexive hulls of prescribed subfamilies.
Section~\ref{sec:universal} realizes all these limits by restricting a
single reflexive contraction. Finally, Section~\ref{sec:atoms}
constructs the desired abelian KS-algebras.

\Needspace{8\baselineskip}
\medskip
\noindent\textbf{Our use of AI and the purpose of this paper.}
ChatGPT generated the vast majority of the mathematical results in
this paper. Our role as authors was to pose the questions and to
guide parts of the investigation.

This paper reports on a student's research for her master's degree.
By the usual standards of mathematical publication, we consider
this work preliminary. At a time when AI is changing the practice
of mathematics at an unprecedented pace, we have two reasons for
posting this account on Hexagon. We want to share our progress
and to give the student a dated public record of the results
obtained so far. When her work is assessed for her degree, we
hope this record will help her show that she did not copy these
results directly from another researcher's work. We recognize
that, in a broader sense, all of us who use AI may be drawing on
the work of others in ways that are difficult to trace.

In some areas of mathematics, research has become a race to be
first. We believe that this emphasis on speed harms the development
of mathematics. When AI generates most of the results, we attach
almost no value to a claim of priority. What matters far more to
us is how mathematicians can come to understand the ideas behind
an AI-generated proof.
Terence Tao's recent paper \emph{A motivated explanation of the
negative solution to the invariant subspace problem}~\cite{Tao}
offers an excellent example. He shows, step by step, how one might
have discovered Claude's construction.

We believe that much of the potential of Claude's construction
remains unexplored. For our part, we have decided to set aside
further generalizations for the time being and devote our attention
to a deeper understanding of the construction itself. We will
continue to revise this paper to explain more clearly what motivates
each step of the construction and what role it plays in the proof.
We hope that this effort will lead us to new and interesting questions.

\section{Realizations and rank-one obstructions}\label{sec:obstruction}

Henceforth $H$ is a separable infinite-dimensional complex Hilbert
space and $\Clb(H)$ is the algebra of bounded linear operators on $H$.
Subspaces are closed unless otherwise specified, and inner products
are linear in the second variable. We identify a subspace $M$ with
its orthogonal projection $P_M$. We use SOT and WOT for the strong
and weak operator topologies, respectively.

For a family $\Cls$ of subspaces, $\Alg\Cls$ consists of the operators
in $\Clb(H)$ that leave each member of $\Cls$ invariant. We write
$\Lat\Cla$ for the lattice of common invariant subspaces of an
algebra $\Cla$ and $\Lat T$ for the invariant subspace lattice of
$T\in\Clb(H)$. Thus $\Cla$ is reflexive if $\Cla=\Alg\Lat\Cla$.
We call $T$ \emph{reflexive} if
\[
 \Alg\Lat T=\overline{\Cb[T]}^{\Wot},
\]
where $\Cb[T]$ is the unital algebra of polynomials in $T$. We write
$\Clp_T$ for its norm closure. A strict contraction satisfies
$\|T\|<1$, and $T$ is quasinilpotent if $\|T^n\|^{1/n}\to0$.

A \emph{realization} of a lattice $X$ is an order isomorphism
$x\mapsto M_x$ onto $\Lat T$. When $X$ carries a topology we also
require $x\mapsto P_{M_x}$ to be a homeomorphism onto its image
in SOT. We give finite lattices the discrete topology. We say the
realization has \emph{infinite-dimensional gaps} if
$\dim(M_y\ominus M_x)=\infty$ whenever $x<y$. Write
\[
 \Clc_T=\{T\}'=\{A\in\Clb(H):AT=TA\},\qquad
 \Cla_S=\Alg\{M_s:s\in S\}\quad(S\subseteq X).
\]
The reflexive hull of the subfamily indexed by $S$ is $\Lat\Cla_S$.
We first use the order on $X$ to find rank-one operators in
$\Cla_S$ and to determine which subspaces they exclude from this hull.

Let $D$ be a lattice with bottom $0$ and top $1$, where $0\ne1$.
We call $a$ an interior element if $0<a<1$. An atom is a minimal
nonzero element, and a coatom is a maximal element below $1$.
The lattice has height two if it has interior elements and each
of them is an atom.

A proper principal filter and a proper principal ideal have union
\[
 B(p,q)=\{x\in D:p\le x\}\cup\{x\in D:x\le q\},
 \qquad p>0,\quad q<1.
\]
The elements $p,q$ need not be comparable. Call $S\subseteq D$
\emph{splitting} if some $B(p,q)$ covers $S$, and
\emph{nonsplitting} otherwise. Equivalently, $S$ is nonsplitting
if for every $i>0$ and $j<1$ there is an $a\in S$ with
$i\nleq a$ and $a\nleq j$. We call $a$ a \emph{witness} for $(i,j)$.

Any two interior elements $a,b$ lie in $B(a,b)$. Three distinct
interior elements are nonsplitting precisely when they form a
double triangle with the endpoints. Indeed, if two have positive
meet, the filter generated by their meet covers both, and the
ideal generated by the third covers the remaining element. The
argument for a proper join is dual. Conversely, if all pairwise
meets are zero and all pairwise joins are one, each half of
$B(p,q)$ covers at most one of the three elements.

For a finite $D$ it suffices to test covers $B(p,q)$ with $p$ an
atom and $q$ a coatom. Indeed every positive element dominates an
atom and every element below the top lies below a coatom.

The two parts of $B(p,q)$ correspond to the two ways a subspace
can be invariant under a rank-one operator. If the subspace is
not contained in the kernel, the image of one of its vectors
spans the range, so invariance forces it to contain the range.

\begin{lemma}\label{lem:rank}
In any realization of $X$, if $S\subseteq B(p,q)$ then
$\Cla_S$ contains all the operators
\begin{equation}\label{eq:rankone}
 w\longmapsto \braket{y}{w}z,\qquad z\in M_p,\quad y\in M_q^\perp .
\end{equation}
For every $r\notin B(p,q)$ one of them fails to preserve $M_r$.
With infinite-dimensional gaps, none of the nonzero operators
in \eqref{eq:rankone} belongs to $\Clc_T$.
\end{lemma}
\begin{proof}
For $s\in S$ either $M_p\subseteq M_s$ or $M_s\subseteq M_q$.
In the first case the range lies in $M_s$, and in the second the
operator annihilates $M_s$. If $r\notin B(p,q)$, choose
$z\in M_p\setminus M_r$ and $u\in M_r\setminus M_q$. Taking
$y=(I-P_{M_q})u$ sends $u$ to $\|y\|^2z\notin M_r$.
The range of a rank-one operator commuting with $T$ would be a
one-dimensional invariant subspace of $T$, excluded by the gap
assumption.
\end{proof}

Let $E_i$ be the orthogonal projection onto a nonzero proper
subspace $M_i$ for $i=1,2$, and suppose
\[
 E_1\wedge E_2=0,\qquad E_1\vee E_2=I .
\]
Thus $M_1\cap M_2=0$ and $\overline{M_1+M_2}=H$. At least
one of the two subspaces, say $M_1$, is infinite dimensional.
For $0\ne y\in M_2^\perp$, the functional
$\varphi=\braket{y}{\,\cdot\,}$ cannot vanish on $M_1$, since it
would then vanish on a dense subspace. Choose $u\in M_1$ with
$\varphi(u)=1$. The rank-one operator
\[
 R_u w=\varphi(w)u,\qquad R_u^2w=\varphi(w)\varphi(u)u=R_u w
\]
is a nontrivial idempotent in $\Alg\{M_1,M_2\}$. Its range lies
in $M_1$ and it annihilates $M_2$. This construction works even
when $M_1+M_2$ is not closed.

Choose $0\ne v\in M_1\cap\ker\varphi$ and set $R_v w=\varphi(w)v$.
Then $R_v$ also preserves both subspaces, but $R_uR_v=0$ and
$R_vR_u=R_v$. Thus $\Alg\{M_1,M_2\}$ is nonabelian. For a double
triangle, at most one atom can contain the range of a rank-one
operator and at most one can lie in its kernel. Hence no rank-one
operator preserves all three atoms.

The covering condition $S\subseteq B(p,q)$ uses only the order
on $X$. To show that every operator commuting with $T$ preserves
each $M_x$, we also use the topology of $X$. In our setting the
finite stages separate distinct points of $X$. More precisely,
consider an inverse sequence of nontrivial finite lattices
\begin{equation}\label{eq:seq}
 \Df_0\xleftarrow{\phi_1}\Df_1\xleftarrow{\phi_2}\Df_2
                \xleftarrow{\phi_3}\cdots .
\end{equation}
The maps are surjective, order preserving and take both endpoints to
the corresponding endpoints. They need not preserve joins or meets.
Let $X$ be the space of compatible paths $x=(x_k)_{k\ge0}$, with
coordinate order and the subspace topology of the product of the
finite discrete spaces. It is compact and metrizable, as is seen by
a diagonal subsequence argument. Every finite-level label occurs on
some path. For $S\subseteq X$ write $S_k=\{x_k:x\in S\}$.
We refer to $X$ as an \emph{ordered inverse limit}. The cylinder
sets obtained by fixing one coordinate form a clopen basis. In
particular the space is zero-dimensional and its order is closed
in $X\times X$. A finite lattice is obtained by taking the constant
sequence with identity bonding maps.

The height-two examples explain why we allow maps that need not
preserve the lattice operations. If distinct atoms $t_n$ converge
to an atom $t$ and $t_n\ne t$, then $t_n\wedge t=0$ for every $n$,
whereas $t\wedge t=t$. Such a lattice cannot be a topological
inverse limit with coordinatewise meets.

\Needspace{8\baselineskip}
\begin{lemma}\label{lem:complete}
Every ordered inverse limit is a complete lattice.
\end{lemma}
\begin{proof}
For any $S\subseteq X$ and each $k$ choose a path through
$\bigvee S_k$. At every level up to $k$ it dominates the projections
of $S$ and is below the projection of every upper bound of $S$.
Any subsequential limit as $k\to\infty$ is therefore $\bigvee S$.
The dual argument gives meets. The lattice operations need not be
coordinatewise.
\end{proof}

\Needspace{10\baselineskip}
In a realization of $X$, the clopen cylinders separate the members
of $\Lat T$. In particular, a continuous path in $\Lat T$ must be
constant. We apply this observation to the orbit of a subspace
under invertible operators commuting with $T$.

\begin{lemma}\label{lem:orbit}
If $\Lat T$ is totally disconnected in SOT, then
$\Clc_T\subseteq\Alg\Lat T$.
\end{lemma}
\begin{proof}
Take $C\in\Clc_T$ and $M\in\Lat T$. For $0\le t<1/(1+\|C\|)$ the
operator $I+tC$ is invertible by the geometric series. Its restriction
$V_t$ to $M$ has closed $T$-invariant range and is bounded below.
The orthogonal projection onto this range is
$V_t(V_t^*V_t)^{-1}V_t^*$, as is seen by applying it on the range
and its orthogonal complement. Inversion is locally norm-continuous
by the same series, so the projections form a continuous path.
They must be constant. Thus $(I+tC)M=M$ and $CM\subseteq M$.
\end{proof}

Lemma~\ref{lem:rank} excludes from the reflexive hull every label
missed by some cover of $S$. For any bounded lattice $X$ the
remaining labels form the set
\begin{equation}\label{eq:hullop}
 \Clh_X(S)=
 \bigcap_{\substack{p>0,\ q<1\\ S\subseteq B(p,q)}} B(p,q),
 \qquad \bigcap\varnothing=X .
\end{equation}
This defines a closure operation on subsets of $X$. In terms of
witnesses we have
\begin{equation}\label{eq:witness}
 x\in\Clh_X(S)
 \quad\Longleftrightarrow\quad
 \text{every pair }i\nleq x,\ x\nleq j
 \text{ has a witness in }S .
\end{equation}

\begin{theorem}\label{thm:obstruction}
For every realization of an ordered inverse limit $X$ and every
$S\subseteq X$ one has
\[
 \Clc_T\subseteq\Cla_S,\qquad
 \Lat\Cla_S\subseteq\{M_x:x\in\Clh_X(S)\}.
\]
If the gaps are infinite-dimensional, the first inclusion is strict
for every splitting $S$. In particular a reflexive realization with
these gaps requires that $X$ be nonsplitting.
\end{theorem}
\begin{proof}
The clopen cylinders separate points. Apply Lemma~\ref{lem:orbit}
and use $\Alg\Lat T\subseteq\Cla_S$. Since $T\in\Cla_S$, every member
of $\Lat\Cla_S$ equals some $M_x$. If $x\notin\Clh_X(S)$, choose
a cover $B(p,q)$ of $S$ missing $x$. Lemma~\ref{lem:rank} gives
an operator in $\Cla_S$ moving a vector of $M_x$ outside $M_x$.
For any cover of $S$, both $M_p$ and $M_q^\perp$ contain nonzero
vectors. Under the gap assumption their rank-one operator belongs
to $\Cla_S\setminus\Clc_T$. Take $S=X$ and use
$\overline{\Cb[T]}^{\Wot}\subseteq\Clc_T$, since multiplication by
a fixed operator on either side is WOT continuous.
\end{proof}

Theorem~\ref{thm:obstruction} gives the necessary condition in
Theorem~\ref{thm:criterion}. For the converse we must control both
$\Lat T$ and $\Alg\Lat T$ in the same construction. To prescribe
the invariant subspaces we adapt the cyclic nilpotent blocks and
the averaging of two isometric
embeddings in Claude's construction~\cite[Sections~2--5]{Claude}.
At a finite stage we put a block at each position $(i,j)$ for
which $i\nleq j$. For a label $a$, the rows with $i\le a$ and
the dual columns with $j\ge a$ are orthogonal, since a position
common to both would require $i\le a\le j$. Following the labels
$x_k$ along a path $x$ gives, in the limit, $M_x$ and $M_x^\perp$.
Lemma~\ref{lem:separate} then identifies the pairs of vectors $u,v$
for which $\braket{v}{p(T)u}=0$ for every polynomial $p$.

To control the algebra preserving these subspaces we use the
witnesses for nonsplitting. A witness $a$ for $(i,j)$ gives us
two positions $(i,a)$ and $(a,j)$, even when $(i,j)$ itself is absent.
Section~\ref{sec:finite} uses these positions to test compressions
on two coordinate spaces and two graphs, adapting the argument of
Lomonosov and Nazarov presented in~\cite[Section~5]{LS}.
Section~\ref{sec:hull} explains when the witnesses can be found at
finite levels. In Section~\ref{sec:realize} we pass the tests to
the limit and approximate every contraction in $\Clc_T$ by contractive
polynomials in $T$.

\Needspace{11\baselineskip}
\section{Finite arrays and compression tests}\label{sec:finite}

Our aim is to force an operator preserving a chosen family of
subspaces to commute with $T$. At a finite stage we can test
invariance on a larger space and use the tests to control a
compression to the original space. For commutation we approximate
the whole compression by a coordinate multiplier. To put a single
subspace in the reflexive hull it suffices to estimate individual
matrix coefficients. Lemma~\ref{lem:lift} gives both estimates
on the same array.

We encode a nontrivial finite lattice $D$ by an array of polynomial
blocks. Its rows are indexed by $i>0$, its columns by $j<1$, and
its occupied positions form the set
\[
 \Omega=\Omega(D)=\{(i,j)\in D\times D:i\nleq j\}.
\]
For a double triangle, the part of the array indexed by the three
atoms has exactly six occupied positions, one for each ordered pair
of distinct atoms. We also use the row indexed by $1$ and the column
indexed by $0$. These allow the construction to work even for the
two-element lattice.

Write $D_d=\Cb[z]/(z^d)$ for $d\ge3$, with representatives of degree
less than $d$. The subscript in this notation always denotes the
length of a polynomial block. The lattices in an inverse sequence
are denoted by $\Df_k$. At a completed stage $K=D_d^\Omega$ has
an arbitrary Hilbert norm. The algebra
$\Clr_d=\prod_{\omega\in\Omega}D_d$ acts by coordinatewise
multiplication $M_\varphi$. Write $\Clp(K)$ for all such
multipliers, $Z_K$ for multiplication by $z$ identically in each
position, and
\[
 \Clj(K)=\{M_\varphi:\varphi_\omega\in z^2 D_d\text{ for all }\omega\},
 \qquad
 \Phi_K(u,v)=\max_{G\in\Clj(K)_1}\re\braket{v}{Gu}.
\]
Here a subscript $1$ denotes the closed unit ball. The maximum is
continuous in $(u,v)$ by compactness. It is positive exactly when a
multiplier in $\Clj(K)$ gives a nonzero pairing, by scaling and change
of phase. A polynomial in $Z_K$ uses the same polynomial at all
positions, while a member of $\Clj(K)$ can act independently at each.

An auxiliary array is an algebraic direct sum of positions, each
itself a finite algebraic direct sum of copies of $D_d$, possibly
empty. A copy has \emph{type} $\omega$ if $\varphi$ acts on it by
multiplication by $\varphi_\omega$. Types can repeat, and are kept
even when we change to a new lattice of positions. In $K$ each
position has one copy, of its own type. A module map intertwines these
actions, and a submodule is a subspace invariant under all multipliers.
The notation $\dotplus$ is for algebraic direct sums and $\oplus$ is
for orthogonal ones. The adjoint and operator norm use the given
Hilbert norm, which may couple distinct positions.

On an array $Y$ let $R_i$ retain row $i$ and $C_j$ retain column $j$.
These commuting idempotents commute with the multipliers. They need
not be orthogonal projections. For each $a\in D$ define
\begin{align*}
 \Clu_a(Y)&=\sum_{i\le a}\ran R_i,&
 \Clf_a(Y)&=\sum_{j\ge a}\ran C_j^*
         =\left(\bigcap_{j\ge a}\ker C_j\right)^\perp.
\end{align*}
Indices always range over available rows and columns. In particular
$\Clu_0=\Clf_1=0$ and $\Clu_1=\Clf_0=Y$. Since $i\le a\le j$ excludes
$(i,j)$, we have $\Clu_a(Y)\perp\Clf_a(Y)$. The test at $a$ is
\begin{equation}\label{eq:test}
 \braket{v}{Bu}=0\qquad(u\in\Clu_a(Y),\,v\in\Clf_a(Y)).
\end{equation}
An isometry preserving rows and dual columns sends $\ran R_i$ into
the corresponding row and $\ran C_j^*$ into the corresponding dual
column, hence respects the $\Clu_a,\Clf_a$. This passes each test to
the compression of $B$, by the inner product identity for adjoints.

We use this compatibility to control a compression one rectangle
at a time. The columns specify where the submodule is supported,
and the rows select the components of its image to be estimated.
Write $I_*=D\setminus\{0\}$ and $J_*=D\setminus\{1\}$. For nonempty
$I\subseteq I_*$ and $J\subseteq J_*$ suppose that $S\subseteq D$
supplies witnesses
\begin{equation}\label{eq:liftwitness}
 a_{ij}\in S,\qquad i\nleq a_{ij},\qquad a_{ij}\nleq j
 \qquad (i\in I,\ j\in J).
\end{equation}
The pairs to be tested here range over the entire rectangle $I\times J$,
including pairs with $i\le j$. Each witness makes both $(a_{ij},j)$
and $(i,a_{ij})$ available as positions in $\Omega$.
On the full rectangle $I_*\times J_*$, condition
\eqref{eq:liftwitness} says precisely that $S$ is nonsplitting.

For each finite enlargement fix $0<h<1$. Each new copy of a factor
$D_d$ of a given type is adjoined orthogonally, with orthogonal monomials
$z^l$ of lengths $h^l$ for $0\le l<d$. We may subsequently change
the array coordinates by module isomorphisms. These changes leave the
Hilbert norm and the action by type on the orthogonal summands fixed.

\begin{lemma}\label{lem:rectangle}
Assume \eqref{eq:liftwitness}.
Let $Y$ be an auxiliary array. Let $L\subseteq Y$ be a submodule
isomorphic to a finite direct sum of typed copies of $D_d$, and suppose
that
\begin{equation}\label{eq:liftcolumns}
 \sum_{j\in J} C_j\xi=\xi\qquad(\xi\in L).
\end{equation}
Write $R_I=\sum_{i\in I}R_i$. Given $\gamma>0$, one can enlarge
$Y$ to an array $\widetilde Y$, preserving rows and dual columns, so
that each contraction $B$ on $\widetilde Y$ satisfying
\eqref{eq:test} for $S$ obeys
\begin{equation}\label{eq:liftestimate}
 \dist(R_I P_Y B\xi,R_I L)\le\gamma\|\xi\|
 \qquad(\xi\in L).
\end{equation}
Here $P_Y$ is orthogonal projection and $R_I$ acts on the old array.
In particular $R_I$ need not be an orthogonal projection.
\end{lemma}
\begin{proof}
Fix $i_0\in I$ and $j_0\in J$. In the orthogonal sum use coordinates
\[
 \nu\in Y,\quad \pi\in L,\quad
 \kappa_i\in L\ (i\ne i_0),\quad
 \theta_{ij}\in L\ (j\ne j_0),\quad
 g_{ij}\in Y .
\]
The indices range over $I$ and $J$. Each coordinate after $\nu$
uses a separate copy of the indicated module, with the prescribed
norms and fixed module identifications. The identifications need
not be isometric. Set $\theta_{i j_0}=0$. For $0<t\le1$ define
\begin{align*}
 \sigma_i&=t^{-2}\kappa_i\quad(i\ne i_0),&
 \sigma_{i_0}&=t^{-1}\pi-\sum_{i\ne i_0}\sigma_i,\\
 \alpha_{ij}&=\sigma_i+t\theta_{ij},&
 \omega&=\nu-\sum_{i\in I,\ j\in J}C_j\alpha_{ij}.
\end{align*}
By \eqref{eq:liftcolumns} the last formula becomes
\begin{equation}\label{eq:liftsum}
 \nu=\omega+t^{-1}\pi+t\sum_{i\in I,\ j\in J}C_j\theta_{ij}.
\end{equation}
In particular the map to $\omega$ has norm at most $C/t$ even
though individual $\sigma_i$ can have norm of order $t^{-2}$ as maps.
Below $C$ denotes constants independent of $t$, $B$ and $\xi$.

Keep the entries of $\omega$ at their old positions and append, for
each $(i,j)\in I\times J$, the two entries
\[
 \begin{array}{c|cc}
  \text{position}&(a_{ij},j)&(i,a_{ij})\\ \hline
  \text{entry}&\alpha_{ij}& R_i\omega+t^2g_{ij}.
 \end{array}
\]
Coincident positions receive separate summands. These coordinates are
independent. Indeed, reading $\omega$ and the $\alpha_{ij}$ first
recovers
\[
 \sigma_i=\alpha_{i j_0},\qquad
 \kappa_i=t^2\sigma_i\ (i\ne i_0),\qquad
 \pi=t\sum_i\sigma_i,\qquad
 \theta_{ij}=t^{-1}(\alpha_{ij}-\sigma_i)\ (j\ne j_0).
\]
We then recover $\nu$ by \eqref{eq:liftsum} and the $g_{ij}$ by
subtracting $R_i\omega$ and dividing by $t^2$. All these maps
intertwine the actions by type.

An old vector has $\omega=\nu$ and the only added entries it can have
are $R_i\nu$ in row $i$. Thus old rows are preserved. For every
$q\in J_*$ we have
\[
 C_q P_Y w=C_q\omega(w)+
 \begin{cases}
  \sum_{i\in I} C_q\alpha_{iq}(w),&q\in J,\\
  0,&q\notin J .
 \end{cases}
\]
This reads only new column $q$. Hence
$P_Y\ker\widetilde C_q\subseteq\ker C_q$, where $\widetilde C_q$
retains that column. Taking orthogonal complements proves preservation
of each dual column. In particular the inclusions preserve every
$\Clu_x$ and $\Clf_x$.

Fix $\xi\in L$. Let $\xi_{ij}$ be the vector whose only nonzero
array entry is the added $\alpha_{ij}=\xi$. The inverse formulas
give $\|\xi_{ij}\|\le Ct^{-1}\|\xi\|$. For
$\zeta_i=\sum_{j\in J}\xi_{ij}$ the orthogonal coordinates simplify.
By \eqref{eq:liftcolumns} we have $\nu=\xi$, and $\pi=t\xi$,
with all $\theta$ and $g$ coordinates zero. If $i\ne i_0$ there is
also $\kappa_i=t^2\xi$, and all other $\kappa$ coordinates vanish.
Consequently, writing $\zeta=\zeta_{i_0}$, we have
\begin{equation}\label{eq:liftinputs}
 \|\zeta-\xi\|\le Ct\|\xi\|,\qquad
 \|\zeta_i-\zeta\|\le Ct^2\|\xi\|,\qquad
 \|\zeta\|\le C\|\xi\|.
\end{equation}

The vector $\xi_{ij}$ lies in row $a_{ij}$. The test there forces
the entire column $a_{ij}$ of $B\xi_{ij}$ to vanish, since the dual
of this column is contained in $\Clf_{a_{ij}}(\widetilde Y)$. Its
added entry in row $i$ gives
\[
 R_i\omega(B\xi_{ij})=-t^2g_{ij}(B\xi_{ij}),\qquad
 \|R_i\omega(B\xi_{ij})\|\le Ct\|\xi\|.
\]
Sum in $j$ to bound $R_i\omega(B\zeta_i)$. We can replace every
$\zeta_i$ by the same $\zeta$ because
\[
 \|R_i\omega(B(\zeta-\zeta_i))\|
 \le (C/t)\|\zeta-\zeta_i\|\le Ct\|\xi\|.
\]
Thus $\|R_I\omega(B\zeta)\|\le Ct\|\xi\|$. Applying
\eqref{eq:liftsum} at $B\zeta$ and using \eqref{eq:liftinputs} gives
\[
 \|R_I P_Y B\xi-R_I(t^{-1}\pi(B\zeta))\|
 \le Ct\|\xi\|.
\]
The same vector $t^{-1}\pi(B\zeta)\in L$ works for all selected rows.
Taking $t$ sufficiently small proves \eqref{eq:liftestimate}.
\end{proof}

The next lemma applies Lemma~\ref{lem:rectangle} repeatedly. The
first assertion uses the two coordinate spaces in a direct sum, the
graph of the identity and the graph of an operator that distinguishes
all the factors. The second assertion allows different lower and
upper labels. This freedom will be useful when finite quotients of
a topological lattice preserve only one of its operations.

\begin{lemma}\label{lem:lift}
Let $K=D_d^\Omega$, $\epsilon>0$, and fix $0<h<1$. Let $c_0$ bound
the absolute values of the coefficients of all multipliers in
$\Clj(K)_1$. There exist an auxiliary array $V=K\oplus W$ and
$\kappa>0$ with the following properties. The inclusion preserves
rows and dual columns, and both summands are submodules. The shift
on $W$ has norm at most $h$, and the extension by type of every
$G\in\Clj(K)_1$ has norm on $W$ at most
$c_0\sum_{l=2}^{d-1}h^l$.

For every $S\subseteq D$ and every contraction $B$ on $V$ satisfying
\begin{equation}\label{eq:liftapprox}
 |\braket{y}{Bx}|\le\kappa\|x\|\,\|y\|
 \qquad(a\in S,\ x\in\Clu_a(V),\ y\in\Clf_a(V)),
\end{equation}
both of the following conclusions hold.
\begin{enumerate}
\item Let $e\in D$ with $e>0$. Suppose witnesses in $S$ exist for every
 $i>0,\ j\ngeq e$. Write $X_e=\Clu_e(K)$ and let $\Clp(X_e)$
 be the algebra of all coordinate multipliers on these rows.
 Then $\dist(P_{X_e}B|_{X_e},\Clp(X_e))<\epsilon$.
 For $e=1$ this is the entire compression for a nonsplitting $S$.
\item Suppose $u\le v$ in $D$ and for each $i\nleq v$ and $j\ngeq u$
 there exists $a\in S$ with $i\nleq a$ and $a\nleq j$. Then
 \[
  |\braket{y}{Bx}|\le\epsilon\|x\|\,\|y\|
  \qquad(x\in\Clu_u(K),\ y\in\Clf_v(K)).
 \]
\end{enumerate}
\end{lemma}

\begin{proof}
We first use exact tests and obtain both bounds with $\epsilon/2$.
Every enlargement preserves the tests under compression, since the
two vectors in each matrix coefficient stay in the indicated spaces.
Thus finitely many successive enlargements suffice if each requirement
can be imposed starting at any intermediate array $Y$ containing $K$.

\smallskip
\noindent\emph{Commuting approximants on a sum of rows.}
Fix $S,e$ as in (1). Adjoin an orthogonal copy $X'_e$ of the module
$X_e$ to $Y$, placing each new factor in the position of its original.
This inclusion preserves rows and dual columns. Use the prescribed
norms on $X'_e$ and identify the two modules algebraically.
Let $\Omega_e=\{(p,q)\in\Omega:p\le e\}$. Choose distinct complex numbers $\lambda_\omega$ and let
\[
 J_0=\diag_{\omega\in\Omega_e}(\lambda_\omega I+M_z).
\]
Inside $E=X_e\oplus X'_e$ take $L_1,\ldots,L_4$ to be the ranges of
the four block columns
\[
 \begin{pmatrix}I&0&I&I\\0&I&I&J_0\end{pmatrix}.
\]
Each is a submodule isomorphic to $X_e$. An operator $F$ on $E$
preserving all four is block diagonal by the first two conditions,
has equal blocks $A$ by the third, and satisfies $AJ_0=J_0A$ by
the fourth. Since $\ker(J_0-\lambda_\omega I)^d$ is precisely
the factor at $\omega$, the operator $A$ preserves each factor.
On that factor it commutes with $M_z$ and so acts by multiplication
by the image of $1$. Thus $A\in\Clp(X_e)$.

By compactness of the contraction ball on $E$, there is $\gamma>0$
such that a contraction $F$ with
\[
 \|(I_E-P_{L_b})F|_{L_b}\|\le\gamma\qquad(1\le b\le4)
\]
satisfies $\dist(P_{X_e} F|_{X_e},\Clp(X_e))<\epsilon/2$.
Otherwise a convergent sequence with defects tending to zero would
contradict the exact conclusion. Apply the preceding enlargement
successively to the four $L_b$ with $I=I_*$, $J=\{j:j\ngeq e\}$ and this
$\gamma$. In each application \eqref{eq:liftcolumns} holds because
all four spaces are in $\Clu_e$ and columns with $j\ge e$ vanish there.
Also $R_I$ is the identity. The four fixed submodules remain in the
current array throughout. If $Y_b$ is the array immediately before
the lift for $L_b$, a contraction $B$ satisfying the exact tests on
any subsequent array satisfies
\[
 \dist(P_E B\xi,L_b)\le\dist(P_{Y_b}B\xi,L_b)
 \le\gamma\|\xi\|\qquad(\xi\in L_b).
\]
The last inequality uses \eqref{eq:liftestimate} for the compression
of $B$ to the array immediately after that lift. Hence $F=P_E B|_E$
gives the asserted estimate on $X_e$.

\smallskip
\noindent\emph{Two labels on $K$.}
Fix $S,u,v$ as in (2). For $u=0$ or $v=1$ the conclusion is automatic.
Otherwise use
\[
 I=\{i\in I_*:i\nleq v\},\qquad
 J=\{j\in J_*:j\ngeq u\},\qquad L=\Clu_u(K)\subseteq\Clu_u(Y).
\]
Both index sets are nonempty. The hypothesis gives
\eqref{eq:liftwitness}, and no row $p\le u$ can have an entry in
a column $q\ge u$. This proves \eqref{eq:liftcolumns}. Also
$R_I L=0$ since $u\le v$. Apply \eqref{eq:liftestimate} with
$\gamma=\epsilon/2$.
For a contraction $B$ satisfying the exact tests on any subsequent
array, compression to the enlarged array now gives
\[
 \|R_I P_Y Bx\|\le(\epsilon/2)\|x\|\qquad(x\in\Clu_u(K)).
\]
Here $(I_Y-R_I)P_Y Bx$ lies in $\Clu_v(Y)$. Every $y\in\Clf_v(K)$
lies in $\Clf_v(Y)$ and is orthogonal to that term. Therefore
$\braket{y}{Bx}=\braket{y}{R_I P_Y Bx}$, proving (2) with $\epsilon/2$.
Taking $u=v$ recovers the test at a single label.

\smallskip
\noindent\emph{Approximate tests.}
Perform these constructions for all the indicated families and pairs.
The resulting array $V=K\oplus W$ uses only finitely many new
orthogonal summands. On each new typed copy the shift has norm $h$,
so the asserted bounds on $W$ follow by summing the norms of the
monomial terms and then taking the maximum over copies.

For fixed $S$ the maximum of the test defects
$\|P_{\Clf_a(V)} B|_{\Clu_a(V)}\|$ over $a\in S$ is continuous in $B$,
with value zero for the empty family. The distances in (1) and
the corresponding test defects on $K$ in (2) are continuous as well.
If no common $\kappa>0$ sufficed, a sequence of contractions with
test defects tending to zero would violate a fixed conclusion for
a fixed $S$, after passage to a subsequence by finiteness.
A norm convergent subsequence on $V$ would give a contraction
satisfying the exact tests with a defect at least $\epsilon$ in
that conclusion. This contradicts the bounds with $\epsilon/2$.
\end{proof}

Lemma~\ref{lem:lift} uses a fixed lattice $D$. Given the next
bonding map $\phi:D'\to D$, we must recover the tests on $D$
from those on $D'$. For each $a\in D'$ we approximate the row
space for $\phi(a)$ and its \emph{whole} orthogonal complement by
the row and dual column spaces for $a$, respectively. We will
use both estimates again in Lemma~\ref{lem:limitproj} to prove
convergence of the projections.

\begin{lemma}\label{lem:labels}
Let $\phi:D'\to D$ be a surjective order-preserving map of finite
lattices fixing the endpoints. Given an auxiliary array $V$ on $D$,
$0<h<1$ and $\eta>0$, one can adjoin orthogonal typed copies
with monomial lengths $h^j$ to obtain an array $Y\supseteq V$
on $D'$ satisfying
\begin{equation}\label{eq:labelchange}
\begin{aligned}
 \dist(w,\Clu_a(Y))&\le\eta\|w\| &&(w\in\Clu_{\phi(a)}(V)),\\
 \dist(v,\Clf_a(Y))&\le\eta\|v\| &&(v\in V\ominus\Clu_{\phi(a)}(V))
\end{aligned}
\end{equation}
for all $a\in D'$. The action on the old space is unchanged. A
contribution from old row $i$ to position $(a,b)$ can occur only
if $i\le\phi(a)$ and $i\nleq\phi(b)$.
\end{lemma}
\begin{proof}
For each old row $V_i=\ran R_i$, set
\[
 A_i=\{a\in D':i\le\phi(a)\},\qquad B_i=\{b\in D':i\nleq\phi(b)\}.
\]
Both sets are nonempty and $A_i\times B_i\subseteq\Omega(D')$ by
monotonicity. Replace $V_i$ by
$\Cb^{A_i}\otimes\Cb^{B_i}\otimes V_i$. In the two coordinate spaces
choose standard bases with a distinguished vector in each, called
$e_*$ and $f_*$, respectively. The copies $e_*\otimes f_*\otimes V_i$
together are $V$ with its original norm, including its inner products
between different rows. All other standard tensor copies are orthogonal
to $V$ and to one another and have the prescribed typed norms.

Choose bases $(r_a)_{a\in A_i}$ and $(c_b)_{b\in B_i}$ as follows.
Use $e_*$ at the distinguished index and $e_*+t e_a$ at every other
index for $r_a$, and $f_*$ or $f_*+t f_b$ for $c_b$, with $t>0$.
Let $g_b$ be the basis dual to $c_b$ for the standard Euclidean
inner product, so $\braket{c_b}{g_{b'}}=\delta_{bb'}$. Use
\[
 r_a\otimes g_b\otimes V_i\quad\text{at position }(a,b).
\]
Contributions from different old rows at the same position are
separate summands. Empty positions are allowed. This is a module
change of basis on a Hilbert space whose norm was fixed before $t$.

For $w\in\Clu_{\phi(a)}(V)$ replace each $e_*\otimes f_*\otimes R_iw$
by $r_a\otimes f_*\otimes R_iw$. The sum lies in row $a$ and the
error is at most $Ct\|w\|$. For $v\in V\ominus\Clu_{\phi(a)}(V)$ write
$\lambda_i(w_i)=\braket{v}{w_i}$ on $V_i$. The functional $\braket{v}{\,\cdot\,}$
on $Y$ is, using Euclidean coordinate functionals on the first two
factors,
\[
 \sum_{i\nleq\phi(a)} e_*^*\otimes f_*^*\otimes\lambda_i .
\]
Replace $f_*^*$ by $c_a^*$ in each term. The new functional vanishes
outside column $a$, so its representing vector belongs to
$\ran C_a^*\subseteq\Clf_a(Y)$. The change in norm is at most $Ct\|v\|$.
Both estimates follow from a finite sum of fixed coordinate norms.
The possibly large dual vectors $g_b$ do not enter the estimates.
Taking $t$ small proves \eqref{eq:labelchange}. At the endpoints the
corresponding assertions with zero domain are vacuous.
\end{proof}

For a contraction, the two projections in the change of labels
increase the test defect by at most $2\eta$. We can choose $\eta$
after fixing the tolerance $\kappa$.

\begin{theorem}\label{thm:finite}
Given $K,\epsilon,h,c_0$ as in Lemma~\ref{lem:lift}, one can fix
$V$ and a positive test tolerance $\kappa$ before specifying a
surjection $\phi:D'\to D$ as in Lemma~\ref{lem:labels} or a
precision $\eta>0$. For each such choice there are isometric inclusions
$K\subseteq V\subseteq Y$ satisfying the two compression estimates
on $V$ and \eqref{eq:labelchange} on $Y$. The bounds on the shift
and the extended multipliers on $V\ominus K$ hold on $Y\ominus K$
as well.

More precisely, let $Z$ be a further extension of $Y$ preserving
rows and dual columns. If $B$ is a contraction on $Z$ satisfying
the tests for $S'\subseteq D'$ with defect at most $\rho$ and
$\rho+2\eta\le\kappa$, the conclusions of Lemma~\ref{lem:lift}
hold for the compression to $K$ with $S=\phi(S')$.
\end{theorem}
\begin{proof}
Choose $V,\kappa$ by Lemma~\ref{lem:lift} and keep them fixed.
Lemma~\ref{lem:labels} changes the coordinates on an orthogonal
extension of $V$. The new summands have orthogonal monomials of
length $h^j$ and carry the action by type. Hence the shift on each
has norm at most $h$, and a multiplier in $\Clj(K)_1$ acts there
with norm at most $c_0\sum_{j=2}^{d-1}h^j$. Taking the maximum
with the corresponding bounds on $V\ominus K$ gives the stated
bounds on the orthogonal complement.

Fix $a\in S'$ and unit vectors $u\in\Clu_{\phi(a)}(V)$ and
$v\in\Clf_{\phi(a)}(V)$. The second vector is orthogonal to
$\Clu_{\phi(a)}(V)$. Project $u,v$ in $Y$ onto $\Clu_a(Y),\Clf_a(Y)$,
respectively, obtaining $u',v'$ of norm at most one. Both projection
errors are at most $\eta$. Since the later embedding preserves these
tests, we have
\[
 |\braket{v}{Bu}|\le |\braket{v'}{Bu'}|+\|v-v'\|\|Bu\|
                        +\|v'\|\|B(u-u')\|\le\rho+2\eta .
\]
Thus $P_VB|_V$ satisfies \eqref{eq:liftapprox} for $\phi(S')$.
Apply Lemma~\ref{lem:lift} and use $P_K P_V=P_K$.
\end{proof}

\section{Finite witnesses in inverse limits}\label{sec:hull}

For a fixed finite lattice the witnesses required by
Lemma~\ref{lem:lift} are supplied by the order on that lattice.
For an inverse limit we need witnesses at arbitrarily large finite
levels. A bonding map can identify two distinct atoms, for instance,
so a triple that is nonsplitting in the limit may fail the test at
a given level.

For the sequence~\eqref{eq:seq}, say that
labels $a_k\in\Df_k$ tend to $x\in X$ along a subsequence if
for each fixed $m$ their projections to $\Df_m$ eventually equal
$x_m$. Equivalently, any choice of paths through the labels converges
to $x$. For $S\subseteq X$ consider the following conditions,
each imposed along some subsequence of levels.
\begin{enumerate}
\item[(C)] There are $a_k>0$ tending to $1$ such that $S_k$ supplies witnesses
for all $i>0$, $j\ngeq a_k$ in $\Df_k$.
\item[(H)] For a specified $x$ there are $u_k\le v_k$ with
$u_k,v_k\to x$ such that $S_k$ supplies witnesses for all
$i\nleq v_k$, $j\ngeq u_k$ in $\Df_k$.
\end{enumerate}
In our realization, (C) will give commutation, hence $\Cla_S=\Clc_T$,
and (H) will give membership of $M_x$ in the reflexive hull
$\Lat\Cla_S$. We first establish the two conditions using only the
order and topology of $X$.

\begin{lemma}\label{lem:both}
For a sequence of lattice homomorphisms, nonsplitting of $S$
implies (C), and $x\in\Clh_X(S)$ implies (H).
\end{lemma}
\begin{proof}
Suppose the bonding maps preserve meets and joins. In this case
meets and joins on $X$ are coordinatewise. For every $i,j\in\Df_k$
there is a least lift $i^-$ of $i$ and a greatest lift $j^+$ of $j$.
Indeed the fibers are compact and closed under finite meets and joins.
A family of closed conditions $z\le w$, one for each $w$ in the fiber,
has the finite intersection property there by taking finite meets.
This gives a minimum, and dually a maximum. Moreover
\[
 i\le x_k\ \Longleftrightarrow\ i^-\le x,\qquad
 x_k\le j\ \Longleftrightarrow\ x\le j^+ .
\]
For example the forward direction of the first follows by meeting
$x$ with $i^-$. For $i>0,j<1$ also $i^->0,j^+<1$. Thus if $S$
is nonsplitting all its images are nonsplitting. This gives (C)
with $a_k=1$.

For $x\in\Clh_X(S)$ take $i\nleq x_k$, $j\ngeq x_k$.
Then $x\notin B(i^-,j^+)$. By the definition of $\Clh_X(S)$
some $s\in S$ also lies outside this set, so $s_k$ is a witness.
This gives (H) with $u_k=v_k=x_k$.
\end{proof}

\begin{lemma}\label{lem:clopen}
Let $X$ be a nontrivial compact metrizable zero-dimensional lattice
with continuous meet and join. It has a least and a greatest element.
If $x\nleq y$ there are $a,b\in X$ such that
\[
 a\le x,\quad a\nleq y,\quad y\le b,\quad x\nleq b ,
\]
and both $\uparrow a=\{z:a\le z\}$ and $\downarrow b=\{z:z\le b\}$
are clopen.
\end{lemma}
\begin{proof}
The order is closed since $u\le v$ means $u\wedge v=u$. In any
nonempty compact meet-closed subset the principal lower sets relative
to that subset have the finite intersection property, so there is a
least element. Apply this observation and its dual to $X$.

Choose a clopen set $U$ containing $x$ and missing $x\wedge y$.
Let
\[
 D=\{u:\ \forall w\le x,\quad
        (u\wedge w\in U\ \Longleftrightarrow\ w\in U)\}.
\]
The pairs $(u,w)$ violating the equivalence form a clopen subset
of $X\times\downarrow x$. Its projection onto $X$ is open by the
product topology and closed by compactness. Consequently $D$ is
clopen. It contains $x$, misses $y$ and is closed under meets, by
applying the defining equivalence twice. Let $a$ be its least
element. If $a\le u$ and $w\le x$, then
\[
 u\wedge w\in U\quad\Longleftrightarrow\quad
 a\wedge u\wedge w\in U\quad\Longleftrightarrow\quad
 a\wedge w\in U\quad\Longleftrightarrow\quad w\in U .
\]
Thus $D=\uparrow a$. The dual construction gives $\downarrow b$.
\end{proof}

\begin{lemma}\label{lem:top}
The lattice $X$ of Lemma~\ref{lem:clopen} has a presentation
\eqref{eq:seq} by finite meet quotients $q_k:X\to\Df_k$.
Each $i\in\Df_k$ has a least lift $\ell_k(i)$ with
\[
 \ell_k(i)\le x\quad\Longleftrightarrow\quad i\le q_k(x).
\]
For each $m$ one can choose $k\ge m$ so that whenever
$q_m(x)\nleq q_m(y)$ there exists $b\in X$ satisfying
\begin{equation}\label{eq:dual-refinement}
 x\nleq b,\qquad q_k(z)\le q_k(y)\ \Longrightarrow\ z\le b .
\end{equation}
\end{lemma}
\begin{proof}
There are at most countably many clopen sets, since each is a finite
union of members of a fixed countable base. List all $a$ for which
$\uparrow a$ is clopen as $a_0,a_1,\ldots$, allowing repetitions.
By Lemma~\ref{lem:clopen} we may arrange $a_0>0$. Set
\[
 q_k(x)=\{j\le k:a_j\le x\},\qquad
 \Df_k=q_k(X),\qquad \ell_k(i)=\bigvee_{j\in i} a_j .
\]
We order $\Df_k$ by inclusion. Meets are intersections, the full
set is a top, and the meet of all common upper bounds gives the
join. The condition $a_0>0$ keeps the endpoints distinct. The
bonding maps forget the last index. The stated equivalence follows
from the definition of the join, and $q_k\ell_k(i)=i$ since $i$ is
in the image of $q_k$. All $q_k$ are continuous. They reflect order
jointly by Lemma~\ref{lem:clopen}. Every compatible path is attained
by intersecting its nested nonempty compact fibers. Compactness
therefore gives an order homeomorphism onto the inverse limit.

Suppose \eqref{eq:dual-refinement} fails at every $k\ge m$ and
choose offending pairs $(x_k,y_k)$. Pass to a subsequence converging
to $(x,y)$. The level $m$ labels are eventually fixed, so
$q_m(x)\nleq q_m(y)$ and $x\nleq y$. Choose $\downarrow b$ clopen
with $y\le b$ and $x\nleq b$ by Lemma~\ref{lem:clopen}. Eventually
$x_k\nleq b$. Failure for this $b$ gives $z_k\nleq b$ satisfying
$q_k(z_k)\le q_k(y_k)$. A further subsequence converges to $z\nleq b$,
since the complement of $\downarrow b$ is closed. At each fixed
level $j$, projection from $k\ge j$ gives $q_j(z)\le q_j(y)$ in
the limit. Hence $z\le y\le b$, a contradiction.
\end{proof}

\begin{theorem}\label{thm:witnesses}
For each nontrivial finite lattice or nontrivial compact metrizable
zero-dimensional topological lattice $X$ one can choose a single
presentation \eqref{eq:seq} with the following property for every
$S\subseteq X$. If $S$ is nonsplitting then \textup{(C)} holds.
If $x\in\Clh_X(S)$ then \textup{(H)} holds at $x$.
The same conclusions hold for any given presentation by lattice
homomorphisms.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:both} covers the last assertion and the constant
presentation of a finite lattice. For a topological lattice,
take the presentation of Lemma~\ref{lem:top}. For each $m$ choose
$k=k(m)$ as there. Increasing $k$ preserves
\eqref{eq:dual-refinement}, so the choices may be strictly increasing.
Put
\[
 u_k(x)=q_k(\ell_m(q_m(x))),\qquad v_k(x)=q_k(x).
\]
Then $u_k(x)\le v_k(x)$, and both project to $q_m(x)$ at level $m$,
so they tend to $x$ in the sense defined above.

If $u_k(x)\nleq j$, write $j=q_k(y)$. We have
$q_m(x)\nleq q_m(y)$, for the reverse would give
$\ell_m(q_m(x))\le y$. Take $b$ from \eqref{eq:dual-refinement}.
For $i\in\Df_k$ and $s\in X$ we have
\[
 \ell_k(i)\nleq s,\quad s\nleq b
 \quad\Longrightarrow\quad i\nleq q_k(s),\quad q_k(s)\nleq j .
\]
For (C) take $x=1$ and $a_k=u_k(1)$. This label is positive since
its projection to level $m$ is $1$. For $i>0$ one has
$\ell_k(i)>0$, and $1\nleq b$ gives $b<1$. Nonsplitting supplies
$s\in S\setminus B(\ell_k(i),b)$, giving the required witness.
For (H) take $x\in\Clh_X(S)$ and $i\nleq v_k(x)$. Then
$\ell_k(i)\nleq x$ and $x\nleq b$, so \eqref{eq:witness} again
supplies such an $s$. The presentation is independent of $S$.
\end{proof}

\section{Realization of ordered inverse limits}\label{sec:realize}

We construct the operator in Theorem~\ref{thm:realize} by iterating
the finite step of Lemma~\ref{lem:step}, which combines the
compression tests of Section~\ref{sec:finite} with a construction
that joins cyclic nilpotents. Each path in $X$ then gives an
invariant subspace of $T$. Lemma~\ref{lem:lattice} shows that
these subspaces exhaust $\Lat T$.

The two estimates of Lemma~\ref{lem:lift} then lead to different
conclusions. Approximation by multipliers gives a condition for
$\Cla_S=\Clc_T$. Together with polynomial approximation in $\Clc_T$,
this yields the order criterion in Theorem~\ref{thm:criterion}.
The matrix coefficient estimate tests individual subspaces for
membership in the reflexive hull and leads to the formula in
Theorem~\ref{thm:hull}.

At each finite step we need one polynomial in the new shift
to approximate two independently prescribed multipliers from
$\Clj(K)_1$ on two copies of the preceding space $K$.
We also want to recover $T$ from $f(T)$ for every nonconstant
holomorphic germ $f$ at zero. After subtracting the constant term
and normalizing the first nonzero coefficient, every such germ
belongs to $\Clg_k$ for all sufficiently large $k$, where for $k\ge1$
\[
 \Clg_k=\left\{f(z)=z^m u(z):1\le m\le k,\quad
 u(z)=1+\sum_{j\ge1}u_j z^j,\quad |u_j|\le k^j\right\}.
\]
All are holomorphic near zero. For a nilpotent matrix their evaluation
is a finite sum. We say a family of series is exponentially bounded
if $|[z^j]H|\le C R^j$ with the same finite $C,R$ for the family.

To meet both requirements we use two distinct parameters close
to $1$. Their difference permits interpolation between the two
multipliers. Their proximity to $1$ lets us recover the same shift
at both ends for each $f\in\Clg_k$. The estimates must hold as the
number of intermediate summands increases.

\begin{lemma}\label{lem:continuity}
Fix an integer $d\ge1$ and constants $C>0$, $R,\beta\ge1$.
Suppose $A^d=0$ and $\|A\|,\|B\|\le R$. For every series
$g(z)=\sum_{j\ge0}c_jz^j$ with $|c_j|\le C\beta^j$, the series
for $g(B)$ converges absolutely in norm for sufficiently small
$\|B-A\|$, and
\[
 \|g(B)-g(A)\|\longrightarrow0\qquad\text{as }\ \|B-A\|\to0
\]
uniformly in the series and operators, independently of dimension.
\end{lemma}

\begin{proof}
Telescoping gives $\|B^j-A^j\|\le jR^{j-1}\|B-A\|$ for $j\ge1$.
In particular $x=\beta^d\|B^d\|\le\beta^d dR^{d-1}\|B-A\|$.
For $x<1$, write $j=bd+a$ with $0\le a<d$ to obtain
\[
 \sum_{j\ge d}|c_j|\,\|B^j\|
 \le C\sum_{a=0}^{d-1}(\beta R)^a\sum_{b\ge1}x^b
 =C\frac{x}{1-x}\sum_{a=0}^{d-1}(\beta R)^a .
\]
The finite sum of differences in degrees below $d$ tends uniformly
to zero by the same telescoping estimate.
\end{proof}

A nilpotent $S$ on a space of dimension $q$ is cyclic if some vector
$e$ gives a basis $e,Se,\ldots,S^{q-1}e$. Put
$\Cli(S)=S^2\Cb[S]$. If $v\ne0$ has first nonzero coordinate
$i$ in this basis, numbered from zero, then
\begin{equation}\label{eq:tail}
 \Cli(S)v=\ran S^{i+2},\qquad
 \ker S^j=\ran S^{q-j}\quad(0\le j\le q).
\end{equation}
Indeed $v=S^i p(S)e$ with $p(0)\ne0$, so $p(S)$ has a polynomial
inverse by the finite geometric series. The kernel identity follows
by inspection of the basis. An operator commuting with $S$ is a
polynomial in $S$ since its image of $e$ determines its action on
the basis.

\begin{lemma}\label{lem:join}
Let $d\ge3$ and $k\ge1$ be integers. Let $B_-$ and $B_+$ each be
an orthogonal sum of $\ell\ge1$ copies of $D_d$ with orthonormal
monomials. Given $c,\zeta>0$, one can adjoin finitely many more such
copies orthogonally to form $G=B_-\oplus B_+\oplus W$ and choose a
cyclic nilpotent $S$ on $G$ with the following properties.
\begin{enumerate}
\item The shift $Z_{\rf}$ acting as $M_z$ on every copy satisfies
      $\|S-Z_{\rf}\|<\zeta$.
\item On each of the $2\ell$ original copies prescribe independently
      multiplication by an element of $z^2D_d$ with coefficients of
      modulus at most $c$. For the resulting operator $A$, extended
      by zero on $W$, we have $\dist(A,\Cli(S))<\zeta$.
\item If $v\in G$ has nonzero $B_-$ component, then
      $B_+\subseteq\Cli(S)v$.
\item There is a fixed set $E$ of copies containing all copies in
      $B_-\oplus B_+$. Let $Z_E$ act as $M_z$ on $E$ and as zero
      elsewhere. For each $f\in\Clg_k$ there is a polynomial
      $h_f$ such that $H_f=h_f\circ f$ satisfies
      \[
       H_f(0)=H_f'(0)=0,\qquad \|H_f(S)-Z_E\|<\zeta .
      \]
      There are constants $C,R\ge1$ for this construction such that
      $|[z^j]H_f|\le CR^j$ for all $j\ge0$ and all $f\in\Clg_k$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{One join.}
Fix a cyclic nilpotent $D$ of dimension $r\ge3$, a bound $M$ for
the norms of two targets in $\Cli(D)$, and a tolerance $\alpha>0$.
The two copies of $D$ will be the end summands of a larger block.
The construction is uniform over the two targets.

For $1<s<2$ and $0<t<1$, choose $N\ge2r+1$ and parameters
$u_0,\ldots,u_{N-1}$ satisfying
\[
 u_0=1,\quad u_{N-1}=s,\quad |u_j|\le t\ (0<j<N-1),\qquad
 \prod_{j=0}^{N-1}(1-u_j z)\equiv1\pmod{z^r}.
\]
Start with $(1-z)(1-sz)$ and successively cancel the coefficients
of degrees $a=1,\ldots,r-1$. If the current coefficient of degree
$a$ is $b\ne0$, multiply by $(1-bz^a/p)^p$ for a large integer $p$.
This cancels $b$, leaves lower degrees unchanged and introduces
linear factors with parameters of modulus $|b/p|^{1/a}\le t$.
Adding zero parameters allows $N$ to be any sufficiently large
multiple of $k!$.

On $N$ orthogonal copies set
\[
 (Xv)_j=Dv_j,\qquad (Yv)_j=u_jDv_j+t v_{j-1},\qquad v_{-1}=0 .
\]
These operators commute. Applying $Y-u_jX$ in order from $j=0$
through $N-1$ clears the coordinates successively, since the
preceding coordinate is already zero. Expanding the product using
the congruence and $X^r=0$ gives
\[
 0=\prod_{j=0}^{N-1}(Y-u_jX)=Y^N .
\]
Place a cyclic vector for $D$ in the first copy and call the resulting
vector $e$. The vectors $e_{ab}=X^aY^b e$ for $0\le a<r$, $0\le b<N$
form a basis. For fixed $b$ they are supported in copies $0,\ldots,b$
and their entries in copy $b$ are $t^b$ times a cyclic basis for $D$.
Define
\[
 S e_{ab}=
 \begin{cases}
  e_{a+1,b},&a<r-1,\\
  \kappa e_{0,b+1},&a=r-1,
 \end{cases}
 \qquad e_{0,N}=0 .
\]
For $\kappa>0$ this is a single nilpotent chain of length $rN$ and
$S^r=\kappa Y$, since $Y$ advances the second index and annihilates
the vectors with $b=N-1$. At $\kappa=0$ the operator equals $X$.
Once the basis has been fixed choose $\kappa>0$ so small that
$\|S-X\|<t$.

\smallskip
\noindent\emph{Independent targets.}
Put $Y_s=\diag(D,0,\ldots,0,sD)$. We have
$\|Y-Y_s\|\le(1+\|D\|)t$. Write the two targets as
$p_\pm(D)D^2$ with $\deg p_\pm\le r-3$, allowing zero. The bound $M$
controls all their coefficients by linear independence of
$D^2,\ldots,D^{r-1}$. Form
\[
 U=p_-(S)\frac{sSY-Y^2}{s-1}
   +p_+(S)\frac{Y^2-SY}{s(s-1)} .
\]
Since $Y=\kappa^{-1}S^r$, this is in $\Cli(S)$. Replacing
$(S,Y)$ by $(X,Y_s)$ gives exactly the two targets at the ends
and zero in between. For fixed $s>1$ the substitution changes $U$
by at most $C(D,M,s)t$, independently of $N$ and $\kappa$.
Indeed all four operators have norm at most $1+2\|D\|$, and a
product of length $j$ changes by at most
$j(1+2\|D\|)^{j-1}(1+\|D\|)t$ by telescoping. Hence both the
shift error and the target error are less than $\alpha$ for
sufficiently small $t$.

\smallskip
\noindent\emph{Recovering the same operator at both ends.}
Suppose now that $k!$ divides $r$, as it will for the last join.
Put $Y_1=\diag(D,0,\ldots,0,D)$. For
$f(z)=z^m u(z)\in\Clg_k$, set
\[
 a=r/m,\qquad g(z)=z u(z)^a .
\]
The coefficient of $z$ in $g$ is $1$, so there is a polynomial
$p$ of degree less than $r$ with $p(0)=0$ and
$p(g(z))\equiv z\pmod{z^r}$. Indeed the coefficient of $z^j$ in
$p$ is determined successively by the terms of degrees at most $j$
in $g$ and the lower coefficients of $p$, since $[z^j]g^j=1$.
These operations give a common bound on the coefficients of $p$
for all $f\in\Clg_k$, since $r$ is fixed, $1\le a\le r$,
and $|[z^j]u|\le k^j$.

Define the polynomial $h_f(w)=p(\kappa^{-1}w^a)$. Then
\[
 H_f(z)=h_f(f(z))=p\bigl(\kappa^{-1}z^r u(z)^a\bigr),\qquad
 H_f(S)=p\bigl(Yu(S)^a\bigr).
\]
The series starts in degree at least $r$. At the comparison pair
$(X,Y_1)$ the expression on the right equals
$p(Y_1u(X)^a)=Y_1$ by the inverse congruence on the two ends and
$p(0)=0$ elsewhere. We claim that
\[
 \|p(Yu(S)^a)-Y_1\|<\alpha
\]
uniformly in $f$ if $s-1$ and $t$ are small enough. Indeed
$X^r=0$, $\|X\|=\|D\|$ and $\|S-X\|<t$, so
Lemma~\ref{lem:continuity} gives $\|u(S)-u(X)\|\to0$ uniformly
as $t\to0$. Also $\|u(X)\|\le\sum_{j<r}k^j\|D\|^j$ and
\[
 \|Y-Y_1\|\le(1+\|D\|)t+(s-1)\|D\|.
\]
Telescoping the powers up to $a$ and then the powers in $p$ proves
the claim with bounds independent of $N$ and $\kappa$.
Thus we may first choose $s>1$ close enough to $1$, then take $t$
small enough for both this claim and the independent target estimate,
and only then choose $N$ and $\kappa$.

After this choice the coefficients of $H_f$ have a common exponential
bound. In fact for $\rho=1/(2k)$ the sum
$\sum_j |[z^j]u|\rho^j$ is at most $2$. Such sums are submultiplicative
by the product formula for series. Applying this to
$p(\kappa^{-1}z^r u(z)^a)$ gives a finite uniform bound for
$\sum_j |[z^j]H_f|\rho^j$, since $\kappa$ is now fixed.

\smallskip
\noindent\emph{Range inclusion.}
The first coordinate of $Y^r v$ is $D^rv_0=0$, and on the last
copy alone $Y$ acts as $sD$, so $Y^r$ annihilates it.
Since $S^{r^2}=\kappa^r Y^r$, a vector $v$ with nonzero first
coordinate is outside $\ran S^{r^2}$. Its first cyclic index $i$
is therefore less than $r^2$. As $N\ge2r+1$,
\[
 i+2\le r^2+1\le rN-r^2,\qquad
 \Cli(S)v\supseteq\ran S^{rN-r^2}=\ker S^{r^2}
\]
by \eqref{eq:tail}. This contains the entire last copy.

\smallskip
\noindent\emph{Several copies at each end.}
Choose $b\ge1$ with $2^b\ge\ell$ and pad each group to $2^b$ copies
with zero targets. Perform $b$ rounds of pairwise joins within each
group and a last join between the groups. Use
$\alpha=\zeta/(b+1)$ and $M=(d-2)c+\zeta$. Within each round use
the same matrix for all joins, possible by uniformity over the
targets. Take $N$ divisible by $k!$ in the first round, so that
the dimension $r$ of each input to the last join is divisible by
$k!$. Use the common recovery construction in that last join.

Initially $D=M_z$ and every target has norm at most $(d-2)c$.
After $j$ rounds the shift on all copies of each block is within
$j\alpha$ of its cyclic matrix, and the target extended by zero
to all added copies is within $j\alpha$ of an element of the
corresponding ideal $\Cli$. Both errors start at zero.
Indeed the two ideal approximants used at the next join have norms
at most $(d-2)c+j\alpha\le M$. The intermediate summands have zero
target and carry the preceding cyclic matrix for the shift comparison.
Inherited errors on this orthogonal sum are maxima, each at most
$j\alpha$, and the new errors are strictly less than $(j+1)\alpha$.
This proves (1) and (2). In the last join the first summand contains
$B_-$ and the last contains $B_+$, proving (3).
Take $E$ to consist of all copies in these two end summands.
Then $\|Y_1-Z_E\|\le b\alpha$ by the shift estimate before the last
join. The common recovery estimate gives (4).
\end{proof}

Lemma~\ref{lem:join} handles the terms divisible by $z^2$. To
approximate operators in the commutant we also need to control
the constant and linear coefficients across all positions.
To obtain \eqref{sg:model} we prepend two vectors to each cyclic basis and
choose the norm so that corresponding vectors in different factors
are close. For the operators in the lemma below, commutation forces
the compression to these coordinates to be block diagonal. Contractivity
then forces the blocks to be nearly identical. Number the $m$
positions of $\Omega$ from $1$ to $m$.

\begin{lemma}\label{sg:coeff}
Let $\Clm=\mathop{\dotplus}_{k=1}^m\Clm_k$ be a Hilbert space with
an algebraic decomposition, and let $S_0=\diag(S_1,\ldots,S_m)$,
where each $S_k$ is a cyclic nilpotent on $\Clm_k$ of the same
dimension $q\ge3$. Let $0<\epsilon,\eta<1$.
There is a Hilbert norm on $K^+=D_{q+2}^\Omega$ and an isometric
identification of $\Clm$ with $\ran (Z^+)^2$, where $Z^+=Z_{K^+}$,
carrying $\Clm_k$ into the $k$th factor and satisfying $Z^+|_{\Clm}=S_0$.
If $\Cln_k$ is the span of $1,z$ in the $k$th factor, the norm can
be chosen so that
\begin{align*}
 D_{q+2}^{(k)}=\Cln_k\oplus\Clm_k,\qquad
 \Cln=\mathop{\dotplus}_{k=1}^m\Cln_k,\qquad
 K^+=\Cln\oplus\Clm .
\end{align*}
In particular the orthogonal projection onto $\Clm$ preserves each
factor. We have
\begin{align}
 \|Z^+-(0\oplus S_0)\|&<2\eta,\label{sg:shift}\\
 \|p(Z^+)-(0\oplus p(S_0))\|&<\eta\label{sg:poly}
\end{align}
for $p\in z^2\Cb[z]$ of degree less than $q$ with $\|p(S_0)\|\le2$.

Moreover, there is a constant $\rho<\infty$ such that for every
contraction $B$ commuting with $Z^+$ and all of $\Clj(K^+)$
there are $a,b\in\Cb$ and $G\in\Clj(K^+)$ depending linearly on $B$
(on the entire joint commutant) such that
\begin{equation}\label{sg:model}
 \begin{aligned}
 &W(B)=aI+bZ^++G,\quad |a|\le1,\quad |b|+\|G\|\le \rho,\quad
 \|W(B)\|\le1+2\epsilon,\\
 &\|(B-W(B))|_{\Clm}\|\le\epsilon,\qquad
 \|P_{\Clm} W(B)|_{\Cln}\|\le\epsilon .
 \end{aligned}
\end{equation}
The compression of $W(B)$ to $\Cln$ repeats the compression
of $B$ to the first two-dimensional summand. The model fixes
$p(Z^+)$ for $\deg p<q$, with $a=p(0)$.
In addition, for a prescribed exponentially bounded family of series
$H$ starting in degree at least two, we may require
\begin{equation}\label{eq:serieshead}
 \|H(Z^+)-(0\oplus H(S_0))\|<\eta .
\end{equation}
\end{lemma}

\begin{proof}
\emph{The extra coordinates.}
On $\Cln=\mathop{\dotplus}_{k=1}^m\Cb^2$ put
\begin{equation}\label{sg:norm}
 \|(\nu_k)\|_{\Cln}^2=
 \left\|\sum_{k=1}^m\nu_k\right\|_2^2+s^2\sum_{k=1}^m\|\nu_k\|_2^2,
 \qquad 0<s<1 .
\end{equation}
Make $\Cln$ orthogonal to $\Clm$. Let $\xi_k$ be a cyclic vector of
$S_k$. For $\nu=(u,v)\in\Cb^2$ let $J_2\nu=(0,u)$ and
$T_k\nu=v\xi_k$. On the $k$th copy of $\Cb^2$ together with $\Clm_k$
define
\begin{align*}
 Z_{+,k}=\begin{pmatrix}\eta J_2&0\\s^2T_k&S_k\end{pmatrix},
 \qquad Z^+=\diag(Z_{+,1},\ldots,Z_{+,m}).
\end{align*}
The successive images of $(1,0)$ are $(0,\eta)$, $\eta s^2\xi_k$,
$\eta s^2S_k\xi_k,\ldots,\eta s^2 S_k^{q-1}\xi_k$, and then zero.
Identifying these successive vectors, starting with $(1,0)$, with
$1,z,\ldots,z^{q+1}$ identifies the $k$th copy of $\Cb^2$ with
$\Cln_k$ and $\Clm_k$ with $z^2 D_{q+2}^{(k)}$. This gives all three
decompositions and $\ran (Z^+)^2=\Clm$.

\noindent\emph{Uniform estimates as $s$ decreases.}
For $j\ge1$, block multiplication gives
\begin{align*}
 (Z_{+,k}^j)_{21}=s^2\sum_{l=0}^{j-1}S_k^{j-1-l}T_k(\eta J_2)^l .
\end{align*}
Consequently, for $m$ polynomials $p_k$ of degree less than $q$
with coefficients bounded by a fixed constant, the block of
$\diag_k p_k(Z_{+,k})$ from $\Cln$ to $\Clm$ has norm at most $cs$,
where $c$ is independent of $s$ and of the polynomials. Indeed
its value at $(\nu_k)$ has norm at most
$cs^2(\sum_k\|\nu_k\|_2^2)^{1/2}$ in the fixed space $\Clm$.
Now apply $\|(\nu_k)\|_{\Cln}\ge
s(\sum_k\|\nu_k\|_2^2)^{1/2}$ from \eqref{sg:norm}. By cyclicity the map
$(p_1,\ldots,p_m)\mapsto \diag_k p_k(S_k)$ is injective for
polynomials of degree less than $q$. By finite dimensionality a norm
bound on this operator on $\Clm$ bounds all coefficients
independently of $s$.

The compression of $Z^+$ to $\Cln$ is $m$ copies of $\eta J_2$,
of norm $\eta$ by \eqref{sg:norm} and with square zero. For the
polynomials in \eqref{sg:poly} the compression is therefore zero,
and the coefficient bound just proved applies with $p_k=p$.
The estimates \eqref{sg:shift} and \eqref{sg:poly} follow for all
sufficiently small $s$. For \eqref{eq:serieshead} reduce each
series modulo $z^{q+2}$. The same lower-left block estimate applies
up to degree $q+1$ since $q$ is fixed, and the finitely many
coefficients are uniformly bounded. These extra two degrees do not
affect the diagonal blocks.

\noindent\emph{Comparing the first two coefficients.}
Fix a contraction $B$ commuting with $Z^+$ and $\Clj(K^+)$. Write $B=(B_{kl})$ in the $m$ algebraic
factors. As $B_{kk}$ commutes with $Z_{+,k}$, it is $p_k(Z_{+,k})$ for a
polynomial $p_k$ of degree less than $q+2$. Indeed the image of a
cyclic vector determines a commuting operator, and this image can be
prescribed by a polynomial. Commuting with the multipliers supported
in one factor with entry $z^2$ gives
\begin{align*}
 B_{kl}Z_{+,l}^2=0,\qquad Z_{+,k}^2 B_{kl}=0,\qquad k\ne l .
\end{align*}
Hence the off-diagonal blocks vanish on $\Clm$ and have range in
$\Clm$, since $\ker Z_{+,k}^2=\ran Z_{+,k}^q\subseteq\ran Z_{+,k}^2$.
Write
\begin{align*}
 p_k(z)\equiv a_k+b_k z+g_k(z)\pmod {z^q},
 \qquad g_k\in z^2\Cb[z],\quad \deg g_k<q,
\end{align*}
allowing $g_k=0$. The two diagonal blocks of $B$ with respect to the
orthogonal decomposition $\Cln\oplus\Clm$ are contractions, namely
\begin{align*}
 \diag_k H_k,\qquad \diag_k p_k(S_k),\qquad
 H_k=a_k I+\eta b_kJ_2 .
\end{align*}
In \eqref{sg:norm} use first a vector in one copy and then a vector
with entries $\nu,-\nu$ in copies $k,1$, $k\ne1$. For the second
vector the squared norm is $2s^2\|\nu\|_2^2$, while the squared
norm of its image under the compression is at least
$\|(H_k-H_1)\nu\|_2^2$. Thus
\begin{align*}
 \|H_k\|_2\le1,\qquad
 \|(H_k-H_1)\nu\|_2^2\le2s^2\|\nu\|_2^2 .
\end{align*}
Applying these bounds to $(1,0)$ gives $|a_1|\le1$, $|b_1|\le1/\eta$, and
$|a_k-a_1|,\eta|b_k-b_1|\le\sqrt2\,s$.

\noindent\emph{Replacing the coefficients.}
Set $a=a_1$, $b=b_1$ and $G=\diag_k g_k(Z_{+,k})\in\Clj(K^+)$.
With $W=aI+bZ^++G$, the expression for $B$ on $\Clm$ gives
\begin{align*}
 (B-W)|_{\Clm}
 &=\sum_{k=1}^m\big((a_k-a)I+(b_k-b)S_0\big)P^{\mathrm{alg}}_k,\\
 \|(B-W)|_{\Clm}\|
 &\le\sqrt2\,s\bigl(1+\|S_0\|/\eta\bigr)\sum_{k=1}^m\|P^{\mathrm{alg}}_k\|.
\end{align*}
Here $P^{\mathrm{alg}}_k$ is the coordinate idempotent onto
$\Clm_k$ in the fixed space $\Clm$. Its norm may be large
but is independent of $s$.
The right side is at most $\epsilon$ for small $s$ since the metric
on $\Clm$ is fixed. In the orthogonal decomposition $\Cln\oplus\Clm$
we have
\begin{align*}
 W=\begin{pmatrix}
       \diag_k H_1 & 0\\
       P_{\Clm}W|_{\Cln} & W|_{\Clm}
    \end{pmatrix}.
\end{align*}
The upper left block is contractive by \eqref{sg:norm}, since
the same contraction $H_1$ acts on every summand. The lower right
block has norm at most $1+\epsilon$. To bound the lower left block,
observe that $\|\diag_k p_k(S_k)\|\le1$ bounds the coefficients of
$p_k\bmod z^q$ uniformly in $B$ and $s$. It imposes no bound on the
coefficients of degrees $q,q+1$, but these have been discarded.
Thus the $m$ polynomials $a+bz+g_k$ have uniformly bounded
coefficients, and the earlier estimate gives
$\|P_{\Clm}W|_{\Cln}\|\le cs\le\epsilon$ for small $s$. Consequently
$\|W\|\le\max(1,1+\epsilon)+\epsilon$.
All the smallness conditions on $s$ are independent of $B$. Having
fixed $s$ to satisfy them, take
$\rho=2+2\epsilon+(1+\|Z^+\|)/\eta$ by the triangle inequality.
Indeed $\|G\|\le\|W\|+|a|+|b|\,\|Z^+\|$ and $|b|\le1/\eta$.
All polynomial extraction and truncation operations are linear.
For $B=p(Z^+)$ of degree below $q$ the remainder already equals $p$
in every factor, so the model fixes $B$. The described compression
to the first summand follows since $\Cln\perp\Clm$ and
the off-diagonal entries have range in $\Clm$.
\end{proof}

We now combine these constructions in one induction step.
Theorem~\ref{thm:finite} first gives the array $V$ on which we
test compressions and then the array $Y$ with the new labels.
We apply Lemma~\ref{lem:join} once to two copies of $Y$ and use
the same cyclic matrix at every new position. This allows a
single polynomial to act at all positions. Lemma~\ref{sg:coeff}
then supplies the two initial coordinates in each factor.

\begin{lemma}\label{lem:step}
Let $D,D'$ be nontrivial finite lattices and $d\ge3$.
Fix an order-preserving surjection $\phi:D'\to D$ taking endpoints
to endpoints. Given $K=D_d^{\Omega(D)}$, $k\ge1$ and
$0<\epsilon,\delta<1$, there is a choice of an old-label array
$V\supseteq K$ and $\kappa>0$ as in Lemma~\ref{lem:lift},
with the specified $\epsilon$, such that for any $\eta>0$
chosen after $V,\kappa$ one can
find a new-label array $Y\supseteq V$, a Hilbert space
$K^+=D_{d^+}^{\Omega(D')}$ with $d^+>d$, and isometries
$L_-,L_+:Y\to K^+$ with orthogonal ranges. All inclusions are isometric.
Write $Z^+=Z_{K^+}$ and
\begin{align*}
 I_\pm&=L_\pm|_K,\qquad L=(L_-+L_+)/\sqrt2,\\
 \Psi(A_-,A_+)&=I_-A_-I_-^*+I_+A_+I_+^*,\qquad
 \Psi(A)=\Psi(A,A)\quad(A_-,A_+,A\in\Clb(K)).
\end{align*}
After the label change and before forming $L_\pm$ one may add
finitely many orthogonal typed copies in admissible positions and
perform finitely many rectangle lifts on the new labels, all with
the same monomial lengths $h^j$ as in the proof. The following
assertions hold for any such finite choice.
\begin{enumerate}
\item $K\hookrightarrow V$ and $L:Y\to K^+$ preserve rows and dual
columns for their respective labels. For $a\in D'$ the unit vectors
of $\Clu_{\phi(a)}(V)$ are within $\eta$ of $\Clu_a(Y)$ and those of
$V\ominus\Clu_{\phi(a)}(V)$ within $\eta$ of $\Clf_a(Y)$. Moreover
$LY\subseteq\ran (Z^+)^2$ and $\|Z^+-\Psi(Z_K)\|<\delta$.
\item \emph{Two prescribed actions.} For every $A_-,A_+\in\Clj(K)_1$
      there is $p\in z^2\Cb[z]$ with
      \begin{equation}\label{eq:split}
       \|p(Z^+)\|\le1,\qquad \|p(Z^+)-\Psi(A_-,A_+)\|<\delta .
      \end{equation}
\item \emph{Separation.} There is $\mu>0$ such that the following holds. If $u,v\in K^+$ have norm at most two and
      for some $(i,j)\in\Omega(D')$
      \begin{equation}\label{eq:reach}
       \|R_i L_-^*u\|\ge\epsilon,\qquad \|C_j^*L_+^*v\|\ge\epsilon
      \end{equation}
      with the idempotents on $Y$, then $\Phi_{K^+}(u,v)\ge\mu$.
\item The linear coefficient model of Lemma~\ref{sg:coeff} holds for
$K^+$ with error $\epsilon/(\dim K^+)^2$. In the norm of that lemma
the initial vectors in distinct positions have normalized inner
product $1/(1+s^2)>1/2$.
\item For every $f\in\Clg_k$ there is a polynomial $h_f$ such that
$H_f=h_f\circ f$ has vanishing constant and linear terms and
\begin{equation}\label{eq:recoverstep}
 \|H_f(Z^+)-Z^+\|<\delta .
\end{equation}
The $H_f$ are exponentially bounded with constants allowed to depend
on this completed step.
\end{enumerate}
\end{lemma}
\begin{proof}
Put $\beta=\delta/16$. Finite dimensionality bounds the coefficients
of the multipliers in $\Clj(K)_1$ by some $c_0\ge1$. Fix $0<h<\beta$
so small that $c_0\sum_{j=2}^{d-1}h^j<\beta$. Apply
Theorem~\ref{thm:finite} to get $V,\kappa$ and then, given $\eta$,
the array $Y$. Orthogonal addition of typed copies preserves rows
and dual columns. We may also apply the enlargements in
Lemma~\ref{lem:rectangle} on the new labels. They preserve all
new rows and dual columns and add only orthogonal typed copies
with the prescribed monomial lengths. We use this option later
to handle prescribed families. Write $Y=K\oplus W$, with $W$
including all the added summands in both constructions. As every
change of coordinates intertwines the action by type, $W$ remains
a submodule. The shift and every extension by type of a contraction
in $\Clj(K)$ have norm less than $\beta$ on $W$. From here on
$\Omega=\Omega(D')$ denotes the new set of positions.

\smallskip
\noindent\emph{Two norms on the array.}
A multiplier $A=M_\varphi$ on $K$ lifts to the multiplier
$\widetilde A$ by type on $Y$. For $\Clx=Y^\Omega$ write
$\widetilde A^{(\Omega)}$ for its identical action on each copy of
$Y$. Thus each outer position of $\Clx$ contains the whole inner array
$Y$. Define
\begin{equation}\label{eq:JQ}
 (Jv)_{ij}=R_i v,\qquad Qu=\sum_{(i,j)\in\Omega} C_j u_{ij}
 \qquad(J:Y\to \Clx,\ Q:\Clx\to Y).
\end{equation}
Then $QJ=\sum_{(i,j)\in\Omega} C_j R_i=I_Y$ since $C_jR_i=0$ when $i\le j$.
Since $\widetilde A$ commutes with the row and column idempotents of
$Y$, these formulas give
\[
 \widetilde A^{(\Omega)}J=J\widetilde A,\qquad
 Q\widetilde A^{(\Omega)}=\widetilde A Q.
\]
Give $\Clx$ an auxiliary norm by using the final typed coordinates of $Y$
in every outer position, with orthogonal monomials of lengths $h^r$
for $0\le r<d$ and orthogonal copies. The repeated shift and all
repeated $\widetilde A$ for $A\in\Clj(K)_1$ have norm $<\beta$ in this
auxiliary norm, in particular on their invariant subspace $\ker Q$.

Choose two norms, with $s\in\{-,+\}$, by
\[
 \|u\|_{\Clx_s}^2=\|Qu\|_Y^2+\lambda_s^2\|(I-JQ)u\|_{\hs}^2
 \qquad(\lambda_s>0).
\]
Then $\Clx_s=J_sY\oplus\ker Q$ and $J_s$ is the isometric copy of $J$
with $J_s^*=Q$. Let $D_{ij}:\Clx_-\to Y$ extract position $(i,j)$ and
$H_{ij}:Y\to \Clx_+$ insert into that position. Choose $\lambda_-$ large
and $\lambda_+$ small enough that
\begin{equation}\label{eq:scales}
 \|D_{ij}-R_iQ\|\le\epsilon/4,\qquad
 \|H_{ij}-J_+C_j\|\le\epsilon/4\qquad((i,j)\in\Omega).
\end{equation}
In fact,
\[
 D_{ij}-R_iQ=D_{ij}(I-JQ),\qquad H_{ij}-J_+C_j=(I-JQ)H_{ij}.
\]
The first difference has norm at most
$\lambda_-^{-1}\|D_{ij}|_{\ker Q}\|_{\hs\to Y}$ and the second has
norm $\lambda_+\|(I-JQ)H_{ij}\|_{Y\to\hs}$. The norms multiplying
$\lambda_-^{-1}$ and $\lambda_+$ are independent of both scales.
There are finitely many positions, so the choices are simultaneous.

For $s\in\{-,+\}$ we have an orthogonal decomposition and a matrix
with respect to it,
\[
 \Clx_s=J_sK\oplus J_sW\oplus\ker Q,\qquad
 \widetilde A^{(\Omega)}=
 \begin{pmatrix}
 A&0&0\\
 0&\widetilde A|_W&0\\
 0&0&\widetilde A^{(\Omega)}|_{\ker Q}
 \end{pmatrix},
\]
where the first two spaces are identified via $J_s$.
The last two blocks have norms less than $\beta$ for $A\in\Clj(K)_1$
or $A=Z_K$, by the choice of $W$ and the auxiliary norm, respectively.
On the kernel the same scale occurs in domain and range, so it cancels.

\smallskip
\noindent\emph{A common polynomial for the two prescribed actions.}
Use as reference norm the one with orthonormal monomials in all typed
copies just used for the auxiliary norm. Choose $b\ge h^{1-d}$ with
\[
 b^{-1}\|u\|_{\rf}\le\|u\|\le b\|u\|_{\rf}
 \qquad(u\in \Clx_-\oplus \Clx_+).
\]
Let $B_-,B_+$ be copies of $Y$ with the reference norm on its final
typed coordinates. These coordinates exhibit each $B_s$ as an
orthogonal sum of $\dim(Y)/d$ copies of $D_d$ with orthonormal
monomials. Choose $0<\zeta<\beta/b^2$. Apply Lemma~\ref{lem:join}
once to $B_-,B_+$ with the given step number $k$, $c=c_0$ and this $\zeta$. The result is one
cyclic matrix $S$ on $G=B_-\oplus B_+\oplus W_0$ of dimension $q>d$.
Use this same matrix
in every outer position. Equip the algebraic sum of the $G_{ij}$
with the Hilbert norm given by
\[
 \Clm=\Clx_-\oplus \Clx_+\oplus\bigoplus_{(i,j)\in\Omega} W_{0,ij},
 \qquad \Clx_s=\mathop{\dotplus}_{(i,j)\in\Omega} B_{s,ij},
 \qquad S_0=\diag_{(i,j)\in\Omega} S .
\]
Use the norms already chosen on $\Clx_\pm$ and the auxiliary norm with
monomial lengths $h^r$ on the added summands. The same comparison
constant $b$ works on $\Clm$, independently of the number of
added copies, since their length ratios belong to $[h^{d-1},1]$.
Consequently every matrix $D$ on $\Clm$ satisfies
$\|D\|\le b^2\|D\|_{\rf}$. This comparison was fixed before the
dimension $q$ was known.

View $L_\pm=J_\pm$ as maps into $\Clm$, and temporarily define
$\Psi$ there. In reference norm $S_0$ is within $\zeta$ of the repeated
shift on all copies. In the chosen norm the error is at most $b^2\zeta$.
The repeated shift agrees with $\Psi(Z_K)$ on $J_-K\oplus J_+K$ and
has norm $<\beta$ on the invariant orthogonal complement. Likewise,
for $A_\pm\in\Clj(K)_1$ the matrices $\widetilde A_\pm$ have, in
the reference coordinates of $B_\pm$, the entries of $A_\pm$
repeated according to type. Every coefficient is bounded by $c_0$.
For these targets and zero on $W_0$,
the joining lemma gives \emph{one} polynomial $p\in z^2\Cb[z]$,
used identically in every $G_{ij}$. It can be reduced modulo $z^q$.
The repeated target agrees with $\Psi(A_-,A_+)$ on $J_-K\oplus J_+K$
and has norm $<\beta$ on its orthogonal complement. Consequently
\[
 \|S_0-\Psi(Z_K)\|<2\beta,\qquad
 \|p(S_0)-\Psi(A_-,A_+)\|<2\beta,\qquad \|p(S_0)\|\le 1+2\beta<2.
\]
There is also the estimate
\[
 \|H_f(S_0)-\Psi(Z_K)\|<2\beta\qquad(f\in\Clg_k).
\]
Indeed, Lemma~\ref{lem:join}(4) has error less than $\zeta$ in the
reference norm. The comparison operator $Z_E$, repeated in every
outer position, equals the full repeated shift on $\Clx_-\oplus \Clx_+$.
On each added copy in $W_{0,ij}$ it is either zero or the shift,
of norm $h$. Thus the same $b^2\zeta+\beta$ estimate applies.

\smallskip
\noindent\emph{Adding the initial coordinates.}
Set $d^+=q+2$ so $m_+=d^+|\Omega|$ is known. Apply
Lemma~\ref{sg:coeff} with parameters $\epsilon/m_+^2,\beta$ to
$\Clm,S_0$ and the exponentially bounded family $H_f$.
View $L_\pm$ now as maps into $K^+=\Cln\oplus\Clm$.
The values of $\Psi$ extend by
zero on $\Cln$. Estimates \eqref{sg:shift} and \eqref{sg:poly}
give
\[
 \|Z^+-\Psi(Z_K)\|<4\beta,\qquad
 \|p(Z^+)-\Psi(A_-,A_+)\|<3\beta .
\]
Since $\|\Psi(A_-,A_+)\|\le1$, dividing $p$ by
$\max(1,\|p(Z^+)\|)$ adds at most $3\beta$ to the error. This proves
(2). For the family $H_f$, \eqref{eq:serieshead} gives
\[
 \|H_f(Z^+)-Z^+\|
 \le\|H_f(Z^+)-(0\oplus H_f(S_0))\|
    +\|H_f(S_0)-\Psi(Z_K)\|+\|\Psi(Z_K)-Z^+\|
 <7\beta .
\]
Here the middle term uses $\Psi$ on $\Clm$.
This proves (5), and (4) follows from the coefficient lemma and
\eqref{sg:norm}.

By \eqref{eq:JQ} both $L_s$ send each row into the corresponding new
row of $K^+$ inside $\Clm=\ran (Z^+)^2$. Let $P_s$ be orthogonal
projection onto $\Clx_s$ in $K^+$. Then $L_s^*=QP_s$. To see exactly what
this adjoint does to an outer position $(i,j)$, write its factor as
\[
 D_{q+2}^{(ij)}=\Cln_{ij}\oplus B_{-,ij}\oplus B_{+,ij}
                      \oplus W_{0,ij}.
\]
These four summands are orthogonal by construction, although different
positions need not be orthogonal. For a vector in this position, $P_s$
retains precisely its $B_{s,ij}$ component. It follows that $L_s^*$
maps the position into $\ran C_j$ of $Y$. The kernel of a new column
idempotent is the sum of all the other columns. Its image therefore
lies in the kernel of the corresponding old column idempotent.
Taking orthogonal complements gives the dual column inclusion first
for $L_s$ and then for $L$. Since $L_\pm$ have orthogonal ranges,
$L$ is an isometry. This proves (1).

\smallskip
\noindent\emph{Reaching a vector in a single position.}
Given \eqref{eq:reach}, regard $H_{ij}$ as mapping into $K^+$.
By \eqref{eq:scales} and its adjoint,
\[
 \|D_{ij}P_-u\|\ge\epsilon-(\epsilon/4)\|u\|\ge\epsilon/2,\qquad
 \|H_{ij}^*v\|\ge\epsilon-(\epsilon/4)\|v\|\ge\epsilon/2 .
\]
Thus the component $u_{ij}$ in position $(i,j)$ has nonzero minus
entry. Also $w=H_{ij}H_{ij}^*v\in B_{+,ij}$ has
$\braket{v}{w}=\|H_{ij}^*v\|^2>0$. Let $Z_{ij}^+$ be the shift on this
position. If $u_{ij}\in G_{ij}$, then $w\in\Cli(Z_{ij}^+)u_{ij}$
by Lemma~\ref{lem:join}(3) and $Z_{ij}^+|_{G_{ij}}=S$.
If $u_{ij}$ has a nonzero component among the two initial coordinates,
its first cyclic index is at most one. By \eqref{eq:tail},
\[
 \Cli(Z_{ij}^+)u_{ij}\supseteq\ran (Z_{ij}^+)^3
       = S(G_{ij})\supseteq B_{+,ij}.
\]
For the last inclusion apply Lemma~\ref{lem:join}(3) to any nonzero
minus vector and use $\Cli(S)v'\subseteq S(G_{ij})$ for every $v'$.
In either case a multiplier in $\Clj(K^+)$ supported at $(i,j)$ sends
$u$ to $w$. Thus $\Phi_{K^+}(u,v)>0$. The pairs in (3) form a compact
set, so take the minimum there as $\mu$, or take $\mu=1$ if it is empty.
This proves (3).
\end{proof}

We iterate Lemma~\ref{lem:step} along the sequence~\eqref{eq:seq}.
To obtain a single operator on the completed space, we must
specify both how to embed the vectors and how to extend the
operators. Start with $K_0=D_3^{\Omega(\Df_0)}$. Use orthogonal
monomials at all positions, with $\|z^r\|=2^{-r}$ for $r=0,1,2$.
Then $\|Z_0\|=1/2$.
At step $k\ge1$ use Lemma~\ref{lem:step} with
$\phi=\phi_k$, $K=K_{k-1}$ and $\epsilon_k=2^{-k}/|\Df_k|$.
We specify the tolerances $\delta_k$ and $\eta_k$ below.
Write $d_0=3$, $K_k=D_{d_k}^{\Omega(\Df_k)}$,
$Z_k=Z_{K_k}$, $\Clj_k=\Clj(K_k)$ and $\Phi_k=\Phi_{K_k}$. Add a
subscript $k$ to $V,Y,\kappa,L_\pm,I_\pm,L,\Psi,\mu$.
We identify
\[
 K_{k-1}\subseteq V_k\subseteq Y_k\subseteq K_k,
\]
with $L_k$ giving the last inclusion. In particular
$K_{k-1}\subseteq\ran Z_k^2$. The completion of the union is separable
and infinite-dimensional since $d_k>d_{k-1}$. We take this
completion as our space $H$.
Let $P_k$ be the projection onto $K_k$. The increasing union is dense,
so $P_k\to I$ strongly.

The inclusion of vectors is given by $L_k|_{K_{k-1}}$. To extend
operators from $K_{k-1}$ we use $\Psi_k$. Relative to the two
ranges of $I_{k,\pm}$ and their common orthogonal complement,
\[
 L_k x=2^{-1/2}\begin{pmatrix}x\\x\\0\end{pmatrix},\qquad
 \Psi_k(A)=\begin{pmatrix}A&0&0\\0&A&0\\0&0&0\end{pmatrix}
 \quad (x\in K_{k-1},\ A\in\Clb(K_{k-1})).
\]
Thus $\Psi_k$ is an isometric $*$-homomorphism and
$\Psi_k(A)L_kx=L_kAx$ on the old space. The same formula for $A^*$
shows that the old space reduces $\Psi_k(A)$.

For $B\in\Clb(K_k)$ define $\widehat B$ on $K_l$, $l>k$, by
$(\Psi_l\circ\cdots\circ \Psi_{k+1})(B)$ and on $K_k$ by $B$. These
operators and their adjoints agree on overlaps and have norm $\|B\|$.
They therefore give an isometric $*$-homomorphism into $\Clb(H)$
with $K_k$ reducing $\widehat B$. Since extending $\Psi_k(A)$ gives
the same operator as extending $A$, we have
\begin{equation}\label{eq:extension}
 \|\widehat Z_k-\widehat Z_{k-1}\|<\delta_k,\qquad
 p(\widehat Z_k)=\widehat{p(Z_k)}\quad\text{when }p(0)=0 .
\end{equation}
The zero constant term accounts for the fact that these homomorphisms
need not be unital.
In particular, for each fixed $k$,
$\widehat{I_{K_k}}$ is an orthogonal projection that acts as the
identity on $K_k$.

There are separate tolerances for the label embeddings and for the
operator norm estimates. In particular the numbers $c_j$ in
\eqref{eq:limitbudget} below are positive and determined by $K_j$.
At step $l$ choose $\delta_l$ by \eqref{eq:budget} below, perform the
lifting construction on $K_{l-1}$ and obtain $V_l,\kappa_l$. At this
point choose
\[
 0<\eta_l<2^{-l-6}\min\bigl(\{1\}\cup
   \{c_j,|\Df_j|^{-1},\kappa_{j+1}:0\le j<l\}\bigr).
\]
Then finish the enlargement with that $\eta_l$. In particular
$e_k:=\sum_{s>k}\eta_s$ obeys
\begin{equation}\label{eq:labeltail}
  e_k<2^{-k-6}\min\{1,c_k,|\Df_k|^{-1},\kappa_{k+1}\}.
\end{equation}
All these choices use data already available at the time.

After constructing $K_k$, choose $\Lambda_k\ge1$ so that
\[
 \sum_{a=1}^{d_k-1} a2^{a-1}|p_a|\le\Lambda_k
 \quad\text{if}\quad p(z)=\sum_{a=0}^{d_k-1}p_a z^a,\quad
 \|p(Z_k)\|\le1 .
\]
Such a bound exists since $I,Z_k,\ldots,Z_k^{d_k-1}$ are linearly
independent, as seen on any one factor. For these polynomials and
operators $D,B$ of norms at most two, telescoping powers gives
\begin{equation}\label{eq:lip}
 \|p(D)-p(B)\|\le\Lambda_k\|D-B\|.
\end{equation}

We now specify the accuracy needed for ordinary polynomial
approximation. At a completed level $k\ge1$ put $Z=Z_k$,
$\epsilon=\epsilon_k$ and $\Clm=\ran Z^2$. Let $\Cle_k$
be the set of contractions on $K_k$ commuting with $Z$ and
every member of $\Clj_k$. Lemma~\ref{lem:step}(4) and \eqref{sg:model}
give a finite $\rho_k\ge1$ such that for each $C\in\Cle_k$
one can choose
\begin{equation}\label{eq:scalar-model}
\begin{aligned}
 W&=a I_{K_k}+\lambda Z+G_0,\qquad G_0\in\Clj_k,\qquad
 |a|\le1,\qquad |\lambda|+\|G_0\|\le\rho_k,\\
 \|W\|&\le1+2\epsilon,\qquad
 \|(W-C)|_{\Clm}\|\le\epsilon .
\end{aligned}
\end{equation}
Here $\epsilon/(\dim K_k)^2\le\epsilon$. The key inclusion is
$K_{k-1}\subseteq\Clm$.

Write $[D,G]=DG-GD$. There exists $u_k>0$ such that every contraction
$D$ on $K_k$ satisfies
\begin{equation}\label{eq:scalar-compact}
 \sup_{G\in\{Z\}\cup(\Clj_k)_1}\|[D,G]\|\le2u_k
 \quad\Longrightarrow\quad
 \dist(D,\Cle_k)<\epsilon .
\end{equation}
Indeed, a sequence violating this implication for $u_k$ tending to
zero would have a norm convergent subsequence by finite dimensionality.
Its limit would commute with every test operator and hence belong
to $\Cle_k$, contradicting the distance bound.

For the family of series $H_{k,f}$ obtained in \eqref{eq:recoverstep}
choose a common exponential coefficient bound at this completed step.
Fix a number
\begin{equation}\label{eq:scalar-tolerance}
 0<b_k\le \min\{u_k,\epsilon_k/(1+\rho_k)\}
\end{equation}
small enough that for all operators $A,B$ of norm at most two
with $A^{d_k}=0$ and $\|B-A\|<b_k$ one has
\[
 \|B^{d_k}\|<(k+1)^{-d_k},\qquad
 \sup_{f\in\Clg_k}\|H_{k,f}(B)-H_{k,f}(A)\|<\epsilon_k .
\]
Telescoping powers gives the first estimate. Lemma~\ref{lem:continuity}
with tolerance $\epsilon_k/2$ gives the second, uniformly in the
Hilbert space. Set $b_0=1$.

At the beginning of step $l$, with $b_0=1$ fixed, choose
\begin{equation}\label{eq:budget}
 0<\delta_l<2^{-l-3}\min\bigl(\{1\}\cup
       \{\mu_k,b_k,b_{k-1}/\Lambda_k:1\le k<l\}\bigr).
\end{equation}
The minimum is $1$ for $l=1$. The three quantities $\mu_l,\Lambda_l,b_l$ are used only
in later steps.

By \eqref{eq:extension} and $\sum_{l\ge1}\delta_l<1/8$, the operators
$\widehat Z_k$ converge in norm to an operator $T$. In fact
\begin{equation}\label{eq:strict}
 \|T\|\le\|Z_0\|+\sum_{l\ge1}\delta_l<\frac58 .
\end{equation}
The same bound holds for each $\|\widehat Z_k\|$. For $k\ge1$ summing
\eqref{eq:budget} over $l>k$ yields
\begin{equation}\label{eq:tails}
 \|T-\widehat Z_k\|\le\tau_k:=\sum_{l>k}\delta_l
 <2^{-k-3}\min\{1,\mu_k,b_k,b_{k-1}/\Lambda_k\}.
\end{equation}
In particular $\tau_k<\mu_k/4$, $\tau_k<b_k/2$, and
$\Lambda_k\tau_k<b_{k-1}/2$. The last term tends to zero. This
controls the passage from $\widehat Z_k$ to $T$ even for polynomials
that depend on $k$.

\begin{lemma}\label{lem:normapprox}
For every $k\ge1$ we have
\begin{equation}\label{eq:denseideal}
 \|\widehat Z_k-T\|<b_k,\qquad
 \dist(\widehat G,\Cb[T])<b_k\quad(G\in(\Clj_k)_1).
\end{equation}
\end{lemma}

\begin{proof}
The first assertion follows from \eqref{eq:tails}.
For the second estimate use \eqref{eq:split} at step $k+1$ with
both targets equal to $G$. Reduce $p$ modulo $z^{d_{k+1}}$, retaining
$p(0)=0$ and $\|p(Z_{k+1})\|\le1$. By \eqref{eq:extension},
\eqref{eq:lip} and \eqref{eq:tails},
\[
 \|p(T)-\widehat G\|\le
 \Lambda_{k+1}\tau_{k+1}+
 \|p(Z_{k+1})-\Psi_{k+1}(G)\|<b_k/2+\delta_{k+1}<b_k .
\]
Here $\widehat{\Psi_{k+1}(G)}=\widehat G$ and
$\delta_{k+1}<b_k/2$ by \eqref{eq:budget}. The degree reduction
takes place on the finite space, before evaluating the resulting
polynomial at $T$.
\end{proof}

For the case $\Lat T=\{0,H\}$, Kmita and Lizama~\cite[Theorem~B]{KL}
constructed a quasinilpotent operator whose norm-closed unital
algebra is generated by each nonconstant holomorphic function of
the operator defined near zero. See also Ganz~\cite{Ganz}.
We establish this property for our prescribed lattices.

Here a holomorphic germ at zero is represented by a scalar series
$f(z)=\sum_{j\ge0}a_j z^j$ with $|a_j|\le C R^j$ for some
$C\ge0$ and $R\ge1$. This is equivalent to positive radius of
convergence. We call it nonconstant if $a_m\ne0$ for some $m\ge1$.

\begin{lemma}\label{lem:analytic}
The operator $T$ is quasinilpotent. For each nonconstant holomorphic
germ $f$ at zero we have
\begin{equation}\label{eq:analytic}
 \overline{\Cb[f(T)]}^{\|\cdot\|}=\Clp_T .
\end{equation}
In particular every positive power of $T$ has the same invariant
subspaces and commutant as $T$.
\end{lemma}
\begin{proof}
Take $A=\widehat Z_k$ and $B=T$ in the requirements on $b_k$.
We have $\|T^{d_k}\|<(k+1)^{-d_k}$. For any fixed $k$ write
$j=b d_k+a$ with $0\le a<d_k$. Submultiplicativity gives
$\limsup_j\|T^j\|^{1/j}\le 1/(k+1)$. Thus $T$ is quasinilpotent,
and every scalar power series of positive radius can be evaluated
at $T$ by absolute convergence. Evaluation respects sums and
products by the Cauchy product formula.

Fix a nonconstant germ. Subtract its constant term and divide by
the first nonzero coefficient of positive degree. This preserves
its unital polynomial algebra after evaluation. The resulting
$f(z)=z^m u(z)$ belongs to $\Clg_k$ for all sufficiently large $k$,
since the coefficients of $u$ grow at most exponentially. For such $k$,
\begin{align*}
 \|h_{k,f}(f(T))-T\|
 &\le\|H_{k,f}(T)-H_{k,f}(\widehat Z_k)\|\\
 &\quad+\|H_{k,f}(Z_k)-Z_k\|+\|\widehat Z_k-T\|\\
 &<\epsilon_k+\delta_k+\tau_k\longrightarrow0 .
\end{align*}
Here $H_{k,f}(0)=0$ justifies extending the series with
\eqref{eq:extension} after truncation on the nilpotent. Conversely
$f(T)$ belongs to $\Clp_T$ by convergence of its Taylor
series. This proves \eqref{eq:analytic}. Norm limits preserve
commutation and subspace invariance, so the same lattices and
commutants result.
\end{proof}

We have constructed the limit operator $T$. To associate an
invariant subspace to a path $x=(x_k)$, we will take the strong
limit of the orthogonal projections onto the finite row spaces
$\Clu_{x_k}(K_k)$. The estimates for the change of labels control
these projections on each fixed finite stage.

We identify each finite space with its image in $H$. Thus the inclusion
of $Y_k$ in $K_k$ is $L_k$, whereas $L_{k,-}$ and $L_{k,+}$ are the
two isometries used to test a pair of vectors. All orthogonal
projections onto finite subspaces act on $H$ by zero on the orthogonal
complement. We use $P_k=P_{K_k}$.
Call the sets of paths with a fixed $k$th coordinate the level
$k$ cylinders. We will bound the oscillation of the projections
on each such set. It is important that the bound can be chosen
small compared to the number of cylinders.

For each $(p,q)\in\Omega(\Df_k)$ let $D_{pq}=R_p C_q$ on $K_k$.
This idempotent selects the entire factor at $(p,q)$. It can have
large norm, so at the completion of each level set
\begin{equation}\label{eq:limitbudget}
 c_k=\frac{1}{1+\max_{(p,q)\in\Omega(\Df_k)}\|D_{pq}\|},
 \qquad e_k<c_k/16,\qquad |\Df_k|e_k\longrightarrow0 .
\end{equation}
The two bounds follow from \eqref{eq:labeltail}. The space
$G=\ran D_{pq}$ has dimension $d_k$ and lies in $\Clu_p(K_k)$.
Moreover $D_{pq}$ annihilates $\Clf_q(K_k)^\perp\subseteq\ker C_q$.
Thus for $u\in G$,
\[
 \|u\|=\|D_{pq} P_{\Clf_q(K_k)}u\|
 \le\|D_{pq}\|\cdot\|P_{\Clf_q(K_k)}u\|,
\]
so the projection onto $\Clf_q(K_k)$ is bounded below by $c_k$ on $G$.

\begin{lemma}\label{lem:limitproj}
For each $x\in X$ the orthogonal projections onto
$\Clu_{x_k}(K_k)$ converge strongly to a projection $E_x$.
The map $x\mapsto M_x=\ran E_x$ is an order embedding into
$\Lat T$, is a homeomorphism onto its image, and has
infinite-dimensional gaps. On $K_k$ the projections for any two
paths in one level $k$ cylinder differ by at most $4e_k$ in norm.
\end{lemma}
\begin{proof}
Put $E_{k,a}=P_{\Clu_a(K_k)}$ for $a\in \Df_k$. Fix $x\in X$. For $l>k$
write $h_{k,l}=\sum_{s=k+1}^l\eta_s$. We claim that
\begin{align*}
 \dist(u,\Clu_{x_l}(K_l))&\le h_{k,l}\|u\|
        &&(u\in\Clu_{x_k}(V_{k+1})),\\
 \dist(v,\Clf_{x_l}(K_l))&\le h_{k,l}\|v\|
        &&(v\in V_{k+1}\ominus\Clu_{x_k}(V_{k+1})).
\end{align*}
For $l=k+1$ these are the two estimates at the change of labels,
followed by the exact inclusions into $K_{k+1}$. To pass from $l$
to $l+1$, project the first vector onto $\Clu_{x_l}(K_l)$ and the
second onto $\Clf_{x_l}(K_l)$. The projections have norms at most
$\|u\|,\|v\|$, respectively. The first projected vector belongs to
$\Clu_{x_l}(V_{l+1})$ and the second to
$\Clf_{x_l}(V_{l+1})\subseteq V_{l+1}\ominus\Clu_{x_l}(V_{l+1})$.
Apply the one-step estimates and the triangle inequality.

Decompose $w\in V_{k+1}$ orthogonally as $w=u+v$ with $u,v$ as
above. Since $\Clf_{x_l}(K_l)$ is orthogonal to $\Clu_{x_l}(K_l)$,
\[
 \|E_{l,x_l}w-u\|
 \le \|(I-E_{l,x_l})u\|+\|E_{l,x_l}v\|
 \le h_{k,l}(\|u\|+\|v\|)\le 2e_k\|w\|.
\]
For $w$ in the union of the $K_j$, we can use this inequality for
all sufficiently large $k$ and all $l>k$. Two terms with indices
larger than $k$ then differ on $w$ by at most $4e_k\|w\|$.
The uniform norm bound on the projections and density give a strong
limit on $H$. It is an orthogonal projection since adjoint symmetry
passes to matrix coefficients and products of uniformly bounded
strongly convergent sequences converge strongly. Define
\begin{equation}\label{eq:limits}
 E_x=\SOT\!-\!\lim_{l\to\infty} E_{l,x_l},
 \qquad M_x=\ran E_x .
\end{equation}
In particular
\begin{equation}\label{eq:transfer}
 \big\|(E_x-P_{\Clu_{x_k}(V_{k+1})})|_{V_{k+1}}\big\|\le 2e_k .
\end{equation}
Using the two distance bounds separately and the exact inclusions
through $K_k$ gives, for $W=K_k$ and also for $W=Y_k$ when $k\ge1$,
\begin{equation}\label{eq:rowtransfer}
 \|(I-E_x)|_{\Clu_{x_k}(W)}\|\le e_k,\qquad
 \|E_x|_{\Clf_{x_k}(W)}\|\le e_k .
\end{equation}
If $x_k=y_k$, the finite projection in \eqref{eq:transfer} is the
same for $x$ and $y$. Consequently
\begin{equation}\label{eq:oscillation}
 \|(E_x-E_y)|_{K_k}\|\le 4e_k \qquad(x_k=y_k).
\end{equation}
Density and the uniform bound on $\|E_x\|$ show that $x\mapsto E_x$
is strongly continuous.

The finite shift $Z_k$ preserves $\Clu_{x_k}(K_k)$, so
$(I-E_{k,x_k})\widehat Z_k E_{k,x_k}=0$.
Taking the strong limit using \eqref{eq:extension} and
\eqref{eq:tails} gives $(I-E_x)TE_x=0$. Also $M_0=0$, $M_1=H$,
since the two finite projections are $0$ and $P_k$. If $x\le y$,
the inclusions of the finite rows give $E_{k,y_k}E_{k,x_k}=E_{k,x_k}$
for all $k$, hence $M_x\subseteq M_y$.

If $x\nleq y$, then $x_k\nleq y_k$ for all sufficiently large $k$
by monotonicity of the bonding maps. For each such $k$, take
$G_k=\ran D_{x_k y_k}$. As shown above, this is a $d_k$-dimensional
subspace of $\Clu_{x_k}(K_k)$ on which $P_{\Clf_{y_k}(K_k)}$ is bounded
below by $c_k$.
For a unit vector $u\in G_k$, put
$v=P_{\Clf_{y_k}(K_k)}u/\|P_{\Clf_{y_k}(K_k)}u\|$.
By \eqref{eq:rowtransfer},
\[
 \|(I-E_y)E_xu\|\ge
 |\braket{v}{(I-E_y)E_xu}|
 \ge |\braket{v}{u}|-\|(I-E_x)u\|-\|E_yv\|
 \ge c_k-2e_k>0 .
\]
Thus $(I-E_y)E_x$ has rank at least $d_k$ for arbitrarily large
$k$, and consequently has infinite rank. This proves order reflection.
In particular, if $y<x$, then $M_x\ominus M_y$ is infinite-dimensional.
The continuous injection of $X$ into the projections with the strong
operator topology is a homeomorphism onto its image by compactness
and the Hausdorff property.
\end{proof}

Lemma~\ref{lem:limitproj} embeds $X$ in $\Lat T$. To prove
surjectivity, we ask which pairs of vectors annihilate every
polynomial in $T$. For nonzero $u,v\in H$, the condition
\[
 \braket{v}{p(T)u}=0\qquad\text{for all }p\in\Cb[z]
\]
says that the cyclic subspace $\overline{\Cb[T]u}$ lies in $v^\perp$.
For Claude's operator~\cite{Claude} there are no such pairs.
Here we must show that each such pair comes from a label $x$ with
$u\in M_x$ and $v\in M_x^\perp$. Equivalently, if there is no such
label, some polynomial $p$ must satisfy $\braket{v}{p(T)u}\ne0$.

For $\omega=(u,v)$ write
$\|\omega\|^2=\|u\|^2+\|v\|^2$ and $\Phi_k(\omega)=\Phi_k(u,v)$.
The two isometries in Lemma~\ref{lem:step} let us propagate a
lower bound for $\Phi_k$ on a ball through all later levels.

\begin{lemma}\label{lem:propagate}
Let $k\ge1$, $\alpha\in K_{k-1}\oplus K_{k-1}$ and $r>0$. Suppose
$\Phi_k(\omega)\ge\mu_k$ whenever $\omega\in K_k\oplus K_k$ satisfies
$\|\omega-\alpha\|\le r$. For $l\ge k$ and $\omega\in K_l\oplus K_l$,
\begin{equation}\label{eq:propagate}
 \Phi_l(\omega)\ge
 \mu_k\left(1-\frac{\|\omega-\alpha\|^2}{r^2}\right)
 -\frac{\|\omega\|^2}{2}\sum_{a=k+1}^l\delta_a .
\end{equation}
\end{lemma}

\begin{proof}
For $l=k$ use the hypothesis inside the ball and nonnegativity outside.
For $l>k$ and $\omega=(u,v)$ put
\[
 \omega_s=\sqrt2\,(I_{l,s}^*u,I_{l,s}^*v)
       \in K_{l-1}\oplus K_{l-1},\qquad s\in\{-,+\}.
\]
The ranges of $I_{l,-},I_{l,+}$ are orthogonal, and
$\sqrt2 I_{l,s}^*L_lw=w$ on $K_{l-1}$. Applying
$\sum_s\|I_{l,s}^*w\|^2\le\|w\|^2$ to each component of
$\omega-\beta$ yields
\begin{equation}\label{eq:average}
 \tfrac12\sum_s\|\omega_s-\beta\|^2
 \le\|\omega-\beta\|^2\qquad(\beta=0,\alpha).
\end{equation}
For each sign choose $A_s\in(\Clj_{l-1})_1$ attaining the maximum
for $\omega_s$. The polynomial in \eqref{eq:split} satisfies
$p(Z_l)\in(\Clj_l)_1$, hence
\begin{align*}
 \Phi_l(\omega)
 &\ge\re\braket{v}{p(Z_l)u}\\
 &\ge\re\braket{v}{\Psi_l(A_-,A_+)u}
       -\delta_l\|u\|\|v\|\\
 &\ge\tfrac12\sum_s\Phi_{l-1}(\omega_s)
       -\tfrac12\delta_l\|\omega\|^2 .
\end{align*}
The factor $1/2$ in the sum accounts for both occurrences of $\sqrt2$
in $\omega_s$. Substitute the induction hypothesis at $\omega_s$.
The constant terms average to $\mu_k$. The two negative quadratic
terms are controlled by \eqref{eq:average} at $\alpha$ and $0$,
respectively, which gives \eqref{eq:propagate}.
\end{proof}

\begin{lemma}\label{lem:separate}
For $\xi,\zeta\in H$,
\begin{equation}\label{eq:criterion}
 \braket{\zeta}{p(T)\xi}=0\quad\text{for every }p\in\Cb[z]
 \quad\Longrightarrow\quad
 (\xi,\zeta)\in\bigcup_{x\in X} M_x\times M_x^\perp .
\end{equation}
\end{lemma}

\begin{proof}
The endpoints cover pairs with either component zero. Suppose a pair
is outside the union and normalize both vectors to norm one.
Strong continuity of $E_x$ and compactness give
\[
 a=\min_{x\in X}\max\{\|(I-E_x)\xi\|,\|E_x\zeta\|\}>0 .
\]
Take $r=a/16$. Choose $k\ge1$ so large that
\[
 |\Df_k|\epsilon_k=2^{-k}<a/4,\qquad e_k<a/32,\qquad
 \|(\xi,\zeta)-\alpha\|<r/2,\qquad
 \alpha=(P_{k-1}\xi,P_{k-1}\zeta).
\]
For $(u,v)\in K_k\oplus K_k$ within distance $r$ of $\alpha$ we
have $\|u\|,\|v\|\le1+r<2$. Define
$\sigma=L_{k,-}^*u$ and $\theta=L_{k,+}^*v$ in $Y_k$.
Since $L_{k,s}^*L_k=I_{Y_k}/\sqrt2$,
\begin{align*}
 \|L_k\sigma-\xi/\sqrt2\|
 &\le\|u-P_{k-1}\xi\|+2^{-1/2}\|(I-P_{k-1})\xi\|<2r,\\
 \|L_k\theta-\zeta/\sqrt2\|
 &\le\|v-P_{k-1}\zeta\|+2^{-1/2}\|(I-P_{k-1})\zeta\|<2r .
\end{align*}
Both $\|\sigma\|$ and $\|\theta\|$ exceed $1/2$. For each $b\in \Df_k$
choose $x\in X$ with $x_k=b$. Project $\sigma$ onto $\Clu_b(Y_k)$
and $\theta$ onto $\Clf_b(Y_k)$. By \eqref{eq:rowtransfer}, the images
under $L_k$ of these projections are within $2e_k$ of $M_x$ and
$M_x^\perp$, respectively. The preceding inequalities imply
\begin{equation}\label{eq:distance}
 \max\{\dist(\sigma,\Clu_b(Y_k)),\dist(\theta,\Clf_b(Y_k))\}
 \ge a/\sqrt2-2r-2e_k>a/2 .
\end{equation}

Let $I$ consist of the row labels $p$ with
$\|R_p\sigma\|\ge\epsilon_k$ and $J$ of the column labels $q$ with
$\|C_q^*\theta\|\ge\epsilon_k$. Both sets are nonempty since the
respective components sum to $\sigma$ and $\theta$ and
$|\Df_k|\epsilon_k<1/2$. If $p\le q$ for every $p\in I$, $q\in J$,
then $b=\bigvee I$ satisfies $p\le b\le q$ for all such pairs.
Consequently
\[
 \sum_{p\in I}R_p\sigma\in\Clu_b(Y_k),\qquad
 \sum_{q\in J}C_q^*\theta\in\Clf_b(Y_k).
\]
The omitted terms in each sum have total norm at most
$|\Df_k|\epsilon_k<a/4$, contradicting \eqref{eq:distance}. Thus some
$(p,q)\in\Omega(\Df_k)$ satisfies \eqref{eq:reach}.
Lemma~\ref{lem:step}(3) gives $\Phi_k(u,v)\ge\mu_k$ throughout
the ball.

Fix this $k$. For every $l>k$ the pair
$\omega_l=(P_l\xi,P_l\zeta)$ satisfies $\|\omega_l\|^2\le2$ and
$\|\omega_l-\alpha\|<r/2$ since $P_l$ fixes each component of $\alpha$.
Lemma~\ref{lem:propagate} and \eqref{eq:tails} give a maximizer
$G_l\in(\Clj_l)_1$ with
\[
 \re\braket{P_l\zeta}{G_lP_l\xi}
 =\Phi_l(\omega_l)\ge 3\mu_k/4-\tau_k\ge\mu_k/2 .
\]
By Lemma~\ref{lem:normapprox} and \eqref{eq:denseideal} choose a
polynomial $p_l$ with $\|p_l(T)-\widehat G_l\|<b_l$.
Since $K_l$ reduces $\widehat G_l$ and $\|\widehat G_l\|\le1$,
\[
 \re\braket{\zeta}{p_l(T)\xi}
 \ge\mu_k/2-\|(I-P_l)\zeta\|\,\|(I-P_l)\xi\|-b_l .
\]
The last two terms tend to zero with $l$ while $\mu_k>0$ stays
fixed. This yields a nonzero coefficient, proving the contrapositive.
\end{proof}

For $M\in\Lat T$, Lemma~\ref{lem:separate} assigns to each pair
in $M\oplus M^\perp$ a label $x$ that may depend on the pair.
We need a single label that works for the entire subspace.
For a double triangle this follows because a complex vector space
cannot be a finite union of proper subspaces. For general $X$ we
use the oscillation bound in~\eqref{eq:oscillation} and a finite
grid to obtain the same conclusion.

\Needspace{9\baselineskip}
\begin{lemma}\label{lem:volume}
Let $Q_x$ be strongly continuous orthogonal projections on a Hilbert
space $\Clh$ indexed by $X$. Suppose the subspaces
$\Clh_k$ increase with dense union and
\[
 \|(Q_x-Q_y)|_{\Clh_k}\|\le r_k\quad(x_k=y_k),
 \qquad |\Df_k|r_k\longrightarrow0 .
\]
If a linear subspace $E\subseteq\Clh$ is contained in
$\bigcup_{x\in X}\ran Q_x$, then $E\subseteq\ran Q_x$ for some $x$.
\end{lemma}

\begin{proof}
Otherwise, for every $x$ choose a unit vector $u\in E$ with
$(I-Q_x)u\ne0$. By density and self-adjointness there is a unit
vector $v$ in some $\Clh_j$ with
$|\braket{(I-Q_x)v}{u}|>0$. This remains bounded below by a positive
constant near $x$. By compactness there are finitely many pairs
$(u_i,v_i)$ and a constant $c>0$ such that
\[
 \max_i|\braket{(I-Q_x)v_i}{u_i}|\ge c\qquad (x\in X).
\]

Let $m$ be the number of pairs. Choose $k$ so large that all $v_i$
belong to $\Clh_k$ and $2mNr_k<c$, where $N=|\Df_k|$.
For each $d\in\Df_k$ choose a path $y$ through $d$ and an index $i(d)$
attaining the lower bound at $y$. Put
$f_d(w)=\braket{(I-Q_y)v_{i(d)}}{w}$.

For each $a\in\{0,\ldots,N\}^m$, the vector $w_a=\sum_i a_i u_i$
belongs to $E$. Assign $a$ a label $d=x_k$ by choosing a path $x$
with $w_a\in\ran Q_x$. For this label,
\[
 |f_d(w_a)|=|\braket{(Q_x-Q_y)v_{i(d)}}{w_a}|\le mNr_k .
\]
Two distinct points with the same label $d$ cannot agree in all
coordinates except $i(d)$. Otherwise applying $f_d$ to the difference
of their vectors gives absolute value at least $c$ and at most
$2mNr_k$. Thus deleting coordinate $i(d)$ is injective on the
points with label $d$. There are at most $N(N+1)^{m-1}$ points
in the grid, contradicting its cardinality $(N+1)^m$.
\end{proof}

\begin{lemma}\label{lem:lattice}
The map $x\mapsto M_x$ is an order isomorphism of $X$ onto $\Lat T$
and a homeomorphism for the strong operator topology on the associated
orthogonal projections. Every strict inclusion $M_y\subsetneq M_x$
has $\dim(M_x\ominus M_y)=\infty$.
\end{lemma}

\begin{proof}
It remains to show surjectivity. Let $M\in\Lat T$. Each pair in
$M\oplus M^\perp$ annihilates every polynomial in $T$ in the sense
of \eqref{eq:criterion}. Lemma~\ref{lem:separate} therefore gives
\[
 M\oplus M^\perp\subseteq
 \bigcup_{x\in X}\ran\big(E_x\oplus(I-E_x)\big).
\]
Apply Lemma~\ref{lem:volume} with $\Clh=H\oplus H$,
$\Clh_k=K_k\oplus K_k$, $Q_x=E_x\oplus(I-E_x)$ and
$r_k=4e_k$, using \eqref{eq:oscillation} and \eqref{eq:limitbudget}.
For some $x$ we obtain both $M\subseteq M_x$ and
$M^\perp\subseteq M_x^\perp$, whence $M=M_x$.
\end{proof}

Having identified $\Lat T$, we turn to the algebra $\Cla_S$
determined by a subfamily. Lemmas~\ref{lem:lattice} and~\ref{lem:orbit}
give $\Clc_T\subseteq\Cla_S$ for every $S\subseteq X$.
The two estimates of Lemma~\ref{lem:lift} now serve different
purposes. Under (C) the multiplier estimate gives the reverse
inclusion. Under (H) the matrix coefficient estimate puts a
specified $M_x$ in the reflexive hull.

\begin{lemma}\label{lem:transfer}
For the sequence used in the construction, condition (C) of
Section~\ref{sec:hull} implies $\Cla_S=\Clc_T$, and condition (H)
at $x$ implies $M_x\in\Lat\Cla_S$.
\end{lemma}
\begin{proof}
Fix $S\subseteq X$ and a contraction $A\in\Cla_S$. For $a\in S_k$
choose $x\in S$ with $x_k=a$. The unit vectors $u\in\Clu_a(V_{k+1})$
and $v\in\Clf_a(V_{k+1})$ satisfy
$\|(I-E_x)u\|,\|E_xv\|\le2 e_k$ by \eqref{eq:transfer}. As
$(I-E_x)AE_x=0$, we get
\[
 |\braket{v}{Au}|\le\|(I-E_x)u\|+\|E_xv\|\le4e_k<\kappa_{k+1}.
\]
This holds for the compression to $V_{k+1}$, so
Lemma~\ref{lem:lift} applies with accuracy $\epsilon_{k+1}$.
It also applies to $T$ since $T$ is a contraction.

Here is a useful convergence observation. Suppose $a_k\in\Df_k$
and some paths $y^{(k)}$ through these labels converge to $x$.
Then
\begin{equation}\label{eq:varlabels}
 P_{\Clu_{a_k}(K_k)}\longrightarrow E_x,\qquad
 P_{\Clf_{a_k}(K_k)}\longrightarrow I-E_x
 \quad\text{strongly}.
\end{equation}
On $K_{k-1}$ decompose a vector $w$ in $V_k$ as $u+v$ along
$\Clu_{\phi_k(a_k)}(V_k)$ and its orthogonal complement.
By the label change, $u,v$ are within $\eta_k\|w\|$ of
$\Clu_{a_k}(K_k)$ and $\Clf_{a_k}(K_k)$, respectively. Orthogonality shows
that the projections of $w$ onto these spaces differ from $u,v$ by
at most $2\eta_k\|w\|$ each. By \eqref{eq:transfer} at $k-1$, these
$u,v$ differ from $E_{y^{(k)}}w,(I-E_{y^{(k)}})w$ by at most
$2e_{k-1}\|w\|$. Now use continuity, density and contractivity.
The same argument works on a subsequence of levels.

Assume (C), with $a_k\to1$ along the indicated subsequence.
Eventually $a_k>0$ since the bottom and top differ already
at level zero. The compressions of $A,T$ to $\Clu_{a_k}(K_k)$ are within
 $\epsilon_{k+1}$ of commuting
multipliers by Lemma~\ref{lem:lift}(1). By
$\|[B,C]\|\le2\|B\|\|C\|$ their commutator tends to zero in norm.
Extend the compressions by zero. By \eqref{eq:varlabels} these uniformly
bounded operators converge strongly to $A,T$, so their products
converge strongly to the respective products. Hence $AT=TA$.
Scaling gives the inclusion for all of $\Cla_S$ and the reverse
inclusion was proved above. In particular this applies with $a_k=1$
if $S_k$ is nonsplitting at arbitrarily large levels.

Under (H), apply Lemma~\ref{lem:lift}(2) to $u_k,v_k$ to obtain
\[
 \|P_{\Clf_{v_k}(K_k)}A P_{\Clu_{u_k}(K_k)}\|\le\epsilon_{k+1}.
\]
Taking the strong limit along the subsequence gives
$(I-E_x)AE_x=0$, as desired.
\end{proof}

For the presentations in Theorem~\ref{thm:witnesses}, nonsplitting
of $S$ gives (C) and $x\in\Clh_X(S)$ gives (H) at $x$. Thus
Lemma~\ref{lem:transfer} applies to all subfamilies in a single
realization. For general order-preserving maps
a nonzero row label may project to zero and a proper column label
to the top. A nonsplitting set of paths can therefore have splitting
images at finite levels.

For a prescribed countable collection of subfamilies we can adapt
the construction. We insert further lifts immediately after a
change of labels, when we know which positions can be occupied.
The next lemma supplies the witnesses for these lifts by comparing
two levels.
Write $\pi_{mn}:\Df_n\to\Df_m$ for the composite bonding map
when $m\le n$, with $\pi_{mm}$ the identity.

\begin{lemma}\label{lem:fine}
For $S\subseteq X$ and $x\in\Clh_X(S)$, fix a level $m$.
For all sufficiently large $n>m$, every pair $i,j\in\Df_n$ with
\begin{equation}\label{eq:coarsepair}
 \pi_{mn}(i)\nleq x_m,\qquad x_m\nleq\pi_{mn}(j)
\end{equation}
has a witness in $S_n$.
If $S$ is nonsplitting, the same conclusion about witnesses holds
for all sufficiently large $n$ under the weaker conditions
\begin{equation}\label{eq:coarseends}
 \pi_{mn}(i)>0,\qquad \pi_{mn}(j)<1 .
\end{equation}
\end{lemma}
\begin{proof}
If the first assertion fails, take a sequence of
counterexamples with $n\to\infty$, lift the two labels to paths,
and pass to a convergent subsequence of the pairs of paths.
The limits $p,q$ satisfy $p_m\nleq x_m$ and $x_m\nleq q_m$.
For each $s\in S$ the absence of a witness gives $i\le s_n$ or
$s_n\le j$ at each of the chosen levels. One alternative holds
infinitely often, so projecting to each fixed level and taking limits
gives $p\le s$ or $s\le q$. Thus $S\subseteq B(p,q)$ whereas
$x\notin B(p,q)$, a contradiction.
For the second assertion the same proof gives $p>0$, $q<1$ and $S\subseteq B(p,q)$,
again a contradiction.
\end{proof}

\begin{lemma}\label{lem:prescribed}
Given a countable collection $\FS$ of subsets of $X$,
we may pass to a subsequence of levels and insert further lifts in
Lemma~\ref{lem:step} so that for each $S\in\FS$,
\[
 x\in\Clh_X(S)\ \Longrightarrow\ M_x\in\Lat\Cla_S,
 \qquad
 S\text{ nonsplitting}\ \Longrightarrow\ \Cla_S=\Clc_T .
\]
All the estimates in the construction continue to hold for the
reindexed sequence.
\end{lemma}
\begin{proof}
For each $S\in\FS$ choose a countable dense subset of
$\Clh_X(S)$, which is closed because every $B(p,q)$ is
closed. List the pairs $(S,x)$ so obtained, together with a
separate requirement for each nonsplitting $S\in\FS$.
Use one requirement per step, repeating each infinitely often.
If the list is empty, use the construction without any change.

Starting at level zero, choose successively larger original levels
according to the requirement at hand. At step $k$ write $m$ for the
previous original level and $n$ for the new one. Use the bonding map
$\pi=\pi_{mn}$ in Lemma~\ref{lem:step}. Thus $K=K_{k-1}$
has labels in $\Df_m$ and $K_k$ has labels in $\Df_n$.
This subsequence gives the same ordered topological space $X$
since each omitted coordinate is recovered by projection. Use all
the bounds in \eqref{eq:labeltail}--\eqref{eq:tails} for the reindexed sequence,
in particular $\epsilon_k=2^{-k}/|\Df_n|$.

Let $Y^0$ be the array immediately after \eqref{eq:labelchange},
before constructing the two isometries. A nonempty position $(i,j)$
in $Y^0$ receives contributions only from old rows $r$ with
\begin{equation}\label{eq:support}
 r\le\pi(i),\qquad r\nleq\pi(j).
\end{equation}
In particular $\pi(i)\nleq\pi(j)$. We now enlarge $Y^0$ to $Y_k$
by Lemma~\ref{lem:rectangle}. It preserves the new
rows and dual columns, so \eqref{eq:labelchange} still holds with
$Y_k$ as target. It also leaves the old action unchanged and adds
only orthogonal typed summands with the prescribed monomial lengths.
Thus the bounds on the complement of $K$ in Lemma~\ref{lem:step}
are unchanged, and the rest of Lemma~\ref{lem:step} applies
verbatim to this $Y_k$.

First consider contractions $B$ on $Y_k$ satisfying all exact tests
for $S_n$. The two choices of additional lifts are as follows.

\smallskip
\noindent\emph{A pair $(S,x)$.}
Choose $n$ using \eqref{eq:coarsepair} and set
\[
 I=\{i:\pi(i)\nleq x_m\},\qquad
 J=\{j:x_m\nleq\pi(j)\},\qquad
 L_0=\Clu_{x_n}(Y^0).
\]
If $x_m=0$ or $1$ the old test is automatic and no lift is needed.
Otherwise $I,J$ are nonempty. The space $L_0$ is a sum of full rows,
hence a sum of typed blocks. For every row $i$ occurring in $L_0$,
$\pi(i)\le x_m$. A position $(i,j)$ there comes from an old row
$r\le\pi(i)$ with $r\nleq\pi(j)$ by \eqref{eq:support}, so
$x_m\nleq\pi(j)$. This proves \eqref{eq:liftcolumns} for $L_0$.
The witnesses required for $I\times J$ come from
\eqref{eq:coarsepair}.

We have $L_0\subseteq\ker R_I$. For the larger space $\ker R_I$
the same row argument gives
$P_V(\ker R_I)\subseteq\Clu_{x_m}(V)$, since all extra standard tensor
copies are orthogonal to $V$. Thus $\ker R_I\perp\Clf_{x_m}(K)$
by preservation of dual columns. Apply \eqref{eq:liftestimate} to
$L_0$ with $\gamma=\epsilon_k/2$. For $u\in\Clu_{x_m}(K)$ set
$u'=P_{L_0}u$. The label change gives $\|u-u'\|\le\eta_k\|u\|$.
Since $R_I L_0=0$ we get
$\|R_I P_{Y^0}Bu'\|\le(\epsilon_k/2)\|u'\|$. The remaining vector
$(I_{Y^0}-R_I)P_{Y^0}Bu'$ lies in $\ker R_I$. Hence for
$v\in\Clf_{x_m}(K)$,
\[
 |\braket{v}{Bu}|
 \le|\braket{v}{R_I P_{Y^0}Bu'}|+\eta_k\|u\|\|v\|
 \le(\epsilon_k/2+\eta_k)\|u\|\|v\| .
\]

\smallskip
\noindent\emph{A nonsplitting $S$.}
Choose $m=m_0<m_1<\cdots<m_4=n$, using \eqref{eq:coarseends}
from $m_{b-1}$ to $m_b$ for $b=1,\ldots,4$. After relabeling,
adjoin an orthogonal typed copy $K'$ of $K$ with all factors in
position $(1,0)$ and the prescribed monomial lengths. Use the four
submodules of $K\oplus K'$ from the proof of Lemma~\ref{lem:lift}(1)
with $e=1$ on the old labels. The diagonal matrix $J_0$ there is
indexed by the original factors of $K$. The four submodules are still
modules over the old algebra acting by type.

For the $b$th lift use
\[
 I_b=\{i:\pi_{m_{b-1},n}(i)>0\},\qquad
 J_b=\{j:\pi_{m_{b-1},n}(j)<1\}.
\]
All occupied positions before this lift lie in $I_b\times J_b$.
For $b=1$ this follows from \eqref{eq:support} and the choice of
$(1,0)$. For each $(i,j)\in I_b\times J_b$ project the labels to
level $m_b$ and choose a witness in $S_{m_b}$. Lift that witness
along a path in $S$ to a label $a_{ij}\in S_n$. The two failed
inequalities persist at level $n$ by monotonicity, and the chosen
witness at level $m_b$ is neither endpoint. Consequently the added
positions $(a_{ij},j)$ and $(i,a_{ij})$ project at $m_b$ to a
nonzero row and a proper column. The same is true of the previous
positions, proving the assertion for the next lift.

Thus $R_{I_b}$ acts as the identity on the array before each lift,
and \eqref{eq:liftcolumns} is automatic. The four graph estimates
in Lemma~\ref{lem:lift}(1), with $\gamma$ chosen there, give
\[
 \dist(P_K B|_K,\Clp(K))<\epsilon_k/2 .
\]

\smallskip
\noindent\emph{Passing to the limit.}
As in the last paragraph of Lemma~\ref{lem:lift}, compactness of
the contraction ball on $Y_k$ gives $\kappa'_k>0$ such that the
estimate imposed at this step holds with $\epsilon_k/2$
replaced by $\epsilon_k$ if the tests for $S_n$ have defects at
most $\kappa'_k$. At later steps $l>k$ impose also
$\eta_l<2^{-l-4}\kappa'_k$ for each earlier $k$. This gives
$2e_k<\kappa'_k$ without changing any previous choice.

Lemmas~\ref{lem:analytic}--\ref{lem:lattice} apply to the
resulting sequence, since the proof of the finite step permits
the extra lifts and the new tolerances affect only later steps.
For a contraction $A\in\Cla_S$, its compression to $Y_k$ satisfies
the required tests with defect at most $2e_k$ by
\eqref{eq:rowtransfer}, using for each label in $S_n$ a path in $S$.
For a fixed pair $(S,x)$ the corresponding subsequence therefore gives
\[
 \|P_{\Clf_{x_m}(K_{k-1})}A P_{\Clu_{x_m}(K_{k-1})}\|
 \le \epsilon_k+\eta_k\longrightarrow0 .
\]
By \eqref{eq:varlabels} this implies $(I-E_x)AE_x=0$.
Strong continuity extends the conclusion from the chosen dense set
to $\Clh_X(S)$.

For each nonsplitting $S$ on our list, along its own subsequence
the compressions of $A$ and $T$ to $K_{k-1}$ are both
within $\epsilon_k$ of the same commutative algebra $\Clp(K_{k-1})$.
Their commutators tend to zero in norm. Strong convergence of the
compressions, extended by zero, gives $AT=TA$. The inclusion
$\Clc_T\subseteq\Cla_S$ follows from Lemma~\ref{lem:orbit}.
\end{proof}

In either construction, if $\Cla_S=\Clc_T$ for some $S$, then
$\Clc_T\subseteq\Alg\Lat T\subseteq\Cla_S$ gives
$\Alg\Lat T=\Clc_T$. To deduce reflexivity it remains to approximate
the operators in $\Clc_T$ by polynomials in $T$. The approximation
below holds for every choice of subfamilies and preserves the
norm bound on the unit ball.

\begin{lemma}\label{lem:density}
For either construction, each contraction $A\in\Clc_T$ is a strong
limit of contractions in $\Cb[T]$. In fact, for each $k\ge1$ there
exists $p_k\in\Cb[z]$ with $\|p_k(T)\|\le1$ and
\[
 \|(p_k(T)-P_k A)|_{K_{k-1}}\|\le6\epsilon_k .
\]
Consequently
\[
 \overline{\Cb[T]}^{\SOT}=\overline{\Cb[T]}^{\Wot}=\Clc_T ,
 \qquad \Clc_T\ \text{is abelian}.
\]
\end{lemma}
\begin{proof}
Fix $k\ge1$ and put $D=P_k A|_{K_k}$, $Z=Z_k$ and
$\epsilon=\epsilon_k$. For $G\in\{Z\}\cup(\Clj_k)_1$,
Lemma~\ref{lem:normapprox} supplies $Y_G\in\Cb[T]$ within $b_k$
of $\widehat G$, with $Y_Z=T$. Since $A$ commutes with $Y_G$
and $K_k$ reduces $\widehat G$,
\[
 [D,G]=P_k[A,\widehat G-Y_G]|_{K_k},
 \qquad \|[D,G]\|\le 2b_k .
\]
Equations \eqref{eq:scalar-compact} and \eqref{eq:scalar-tolerance}
give $C\in\Cle_k$ with $\|C-D\|<\epsilon$. Choose $W$ as
in \eqref{eq:scalar-model}. As $K_{k-1}\subseteq\ran Z^2$,
\[
 \|(W-D)|_{K_{k-1}}\|\le 2\epsilon .
\]

Write $G_0=rG$ with $r=\|G_0\|$ and $G\in(\Clj_k)_1$, taking
$G=0$ if $r=0$. On $H$ compare the operators
\[
 R=aI+\lambda\widehat Z+r\widehat G,\qquad
 F=aI+\lambda T+rY_G\in\Cb[T].
\]
The extension of the identity is the projection $Q=\widehat{I_{K_k}}$.
Thus $R=\widehat W+a(I-Q)$, with $\widehat W=Q\widehat WQ$.
This gives $\|R\|\le\max\{\|W\|,|a|\}\le1+2\epsilon$ and $R|_{K_k}=W$.
Moreover $\|F-R\|\le(|\lambda|+r)b_k\le\epsilon$. It follows that
$p_k(T)=F/(1+3\epsilon)$ is a contraction and
$\|p_k(T)-R\|\le 3\epsilon+\epsilon$. Adding the error on
$K_{k-1}$ proves the asserted bound.

For each $u$ in the increasing union of the $K_j$, all sufficiently
large $k$ satisfy
\[
 \|p_k(T)u-Au\|\le6\epsilon_k\|u\|+\|(I-P_k)Au\|\longrightarrow0 .
\]
The uniform norm bound extends convergence to $H$. Scaling gives
$\Clc_T\subseteq\overline{\Cb[T]}^{\SOT}$, and the WOT closure
is contained in $\Clc_T$ because $\Clc_T$ is WOT closed. Each element
of $\Clc_T$ commutes with every polynomial and therefore with every
WOT limit of polynomials. This proves abelianness.
\end{proof}

For the KS application we also need to identify the diagonal of
this abelian commutant. Here we use the choice of inner product
on the initial coordinates in Lemma~\ref{lem:step}(4).

\begin{lemma}\label{lem:diag}
For either construction,
$\Delta(\Clc_T)=\Cb I$.
\end{lemma}
\begin{proof}
No two nonzero invariant subspaces are orthogonal. For $x,y>0$
take a large $k\ge1$ with $x_k,y_k>0$. In positions $(x_k,0)$ and
$(y_k,0)$ take the normalized initial vectors of
Lemma~\ref{lem:step}(4), using the same vector if the positions
coincide. Their inner product is greater than $1/2$. By
\eqref{eq:rowtransfer} projecting the vectors to $M_x,M_y$ changes
this inner product by at most $2e_k$. It remains nonzero.

Suppose $\Clc_T\cap\Clc_T^*$ contains a nonscalar element. Its real or imaginary
part gives a nonscalar self-adjoint member of $\Clc_T$. Its quadratic form
takes two different values on unit vectors by polarization. Subtract
their midpoint times $I$ and normalize to get a self-adjoint contraction
$B\in\Clc_T$ whose quadratic form takes both signs.

For completeness we construct a positive square root of $B^2$ inside
$\Clc_T$. Put $R=I-B^2$. Then $R\ge0$ and $\|R\|\le1$, the latter since
$\|Rx\|^2=\|x\|^2-2\|Bx\|^2+\|B^2x\|^2\le\|x\|^2$.
Set
\[
 C_0=0,\qquad C_{j+1}=(R+C_j^2)/2,\qquad
 t_0=0,\qquad t_{j+1}=(1+t_j^2)/2 .
\]
Inductively $0\le C_j$, $\|C_j\|\le t_j$ and $0\le t_j\uparrow1$.
For $j\ge1$ we have
\[
 \|C_{j+1}-C_j\|
 \le\tfrac12(t_j+t_{j-1})\|C_j-C_{j-1}\|
 \le t_{j+1}-t_j,
\]
where the last inequality follows by induction from
$\|C_1-C_0\|\le t_1-t_0$. Thus $C_j$ converges in norm to a
positive contraction $C\in\Clc_T$ commuting with $B$. The identity
$2C=R+C^2$ yields $(I-C)^2=B^2$. The positive operator $I-C$
cannot equal $B$ or $-B$ since $B$ takes both signs. Now the two
nonzero self-adjoint members $I-C+B$ and $I-C-B$ of $\Clc_T$ have
product zero. Their range closures would be nonzero orthogonal
$T$-invariant subspaces. This contradiction gives $\Clc_T\cap\Clc_T^*=\Cb I$.
\end{proof}

\Needspace{12\baselineskip}
Liu and Guo~\cite{LG} have announced a realization of every
nontrivial finite lattice as the invariant subspace lattice of a
quasinilpotent operator. For related work on invariant sets in
sequence spaces see Liu, Guo and Deng~\cite{LGD}. The preceding
lemmas give a realization of ordered inverse limits. The two
versions below correspond to applying the tests on the given
sequence in Lemma~\ref{lem:transfer} or adapting the sequence to
prescribed subfamilies in Lemma~\ref{lem:prescribed}.

\begin{theorem}\label{thm:realize}
Every ordered inverse limit $X$ in \eqref{eq:seq} is order
isomorphic and SOT homeomorphic to $\Lat T$ for a quasinilpotent
strict contraction $T$ on a space $H$ with infinite-dimensional gaps.
One can take $\|T\|<5/8$ and require
$\overline{\Cb[f(T)]}^{\|\cdot\|}=\Clp_T$ for every
nonconstant holomorphic germ $f$ at zero. The contractive polynomials
in $T$ are strongly dense in the unit ball of $\Clc_T$, and
\[
 \overline{\Cb[T]}^{\SOT}=\overline{\Cb[T]}^{\Wot}=\Clc_T,\qquad
 \Clc_T\ \text{is abelian},\qquad \Delta(\Clc_T)=\Cb I .
\]
There are two versions of the realization.
\begin{enumerate}
\item For the given sequence one realization satisfies, for all
$S\subseteq X$, the implications
\[
 \textup{(C)}\ \Longrightarrow\ \Cla_S=\Clc_T,\qquad
 \textup{(H) at }x\ \Longrightarrow\ M_x\in\Lat\Cla_S .
\]
In particular $\Cla_S=\Clc_T$ whenever $S_k$ is nonsplitting at
arbitrarily large levels.
\item For any prescribed countable collection of subfamilies one
can instead choose the realization so that, for every $S$ in
the collection, nonsplitting implies $\Cla_S=\Clc_T$ and every
$x\in\Clh_X(S)$ satisfies $M_x\in\Lat\Cla_S$.
\end{enumerate}
In particular every nontrivial finite lattice is attainable, with
no order condition needed for this assertion.
\end{theorem}
\begin{proof}
Use \eqref{eq:strict} and Lemmas~\ref{lem:analytic}
and~\ref{lem:lattice} for the norm, generators and lattice.
Lemmas~\ref{lem:density} and~\ref{lem:diag} give the assertions
about the commutant for the same operator in each case.
Lemma~\ref{lem:transfer} gives (1), taking $a_k=1$ at every
level where $S_k$ is nonsplitting for the special case.
Lemma~\ref{lem:prescribed} gives (2). A constant system gives
the last assertion.
\end{proof}

\Needspace{14\baselineskip}
Taking $S=X$ in Theorem~\ref{thm:realize}(2) gives the converse
to the rank-one obstruction of Theorem~\ref{thm:obstruction}.

\begin{theorem}\label{thm:criterion}
Let $X$ be an ordered inverse limit as in \eqref{eq:seq}. This includes
every nontrivial finite lattice and, by Theorem~\ref{thm:witnesses},
every nontrivial compact metrizable zero-dimensional topological
lattice. The following are equivalent.
\begin{enumerate}
\item There are no $p>0$ and $q<1$ such that
      $X=\{x:p\le x\}\cup\{x:x\le q\}$.
\item $X$ admits a realization with infinite-dimensional gaps by
      a reflexive contraction.
\item Such a realization exists with $T$ a quasinilpotent strict
      contraction and
      $\Alg\Lat T=\overline{\Cb[T]}^{\Wot}=\Clc_T$.
\end{enumerate}
\end{theorem}
\begin{proof}
Theorem~\ref{thm:obstruction} gives (2) $\Rightarrow$ (1).
If (1) holds, apply Theorem~\ref{thm:realize}(2) to the single
prescribed family $S=X$. Its commutation conclusion gives
$\Alg\Lat T=\Clc_T$ and its density conclusion gives the WOT equality
for this $T$. This proves (3), which implies (2) by definition.
\end{proof}

\Needspace{16\baselineskip}
For an arbitrary subfamily $S$, Theorem~\ref{thm:obstruction}
gives an upper bound for $\Lat\Cla_S$. We now use the two
versions of Theorem~\ref{thm:realize} to attain that bound.

\begin{theorem}\label{thm:hull}
For every nontrivial finite lattice $X$, and more generally for
every nontrivial compact metrizable zero-dimensional lattice with
continuous meet and join, there is one realization by a quasinilpotent
strict contraction $T$ with infinite-dimensional gaps such that
\emph{simultaneously for all} $S\subseteq X$,
\begin{align}
 \Lat\Alg\{M_s:s\in S\}
 &=\{M_x:x\in\Clh_X(S)\},\label{eq:hull}\\
 \Alg\{M_s:s\in S\}=\Clc_T
 &\quad\Longleftrightarrow\quad S\text{ is nonsplitting}.
 \label{eq:splitcriterion}
\end{align}
The formula for $\Clh_X$ is \eqref{eq:hullop}. For a general
ordered inverse limit one can require both formulas for any
prescribed countable collection of subsets $S$, each of arbitrary
cardinality. In either case the operator may be chosen reflexive
whenever $X$ is nonsplitting.
\end{theorem}

\begin{proof}
For a finite or topological lattice use the presentation in
Theorem~\ref{thm:witnesses} and apply Theorem~\ref{thm:realize}(1).
Each $S$ satisfies the required positive implications in this
single realization. In the general case insert $X$ into the
prescribed collection and apply Theorem~\ref{thm:realize}(2).
In either case Theorem~\ref{thm:obstruction} supplies the opposite
inclusion for the hull and excludes equality of algebras for every
splitting $S$. For $S=X$, \eqref{eq:splitcriterion} and the WOT
equality of Theorem~\ref{thm:realize} give reflexivity whenever
$X$ is nonsplitting.
\end{proof}

\section{A single reflexive contraction with universal restrictions}\label{sec:universal}

When $\Lat T$ is a double triangle, the restriction of $T$ to
each atom has only the trivial invariant subspaces. What can happen
if three subspaces still determine $\Alg\Lat T$ but there are further
members of $\Lat T$? We will fix two subspaces $R,S$ and vary the
third, $M$, while keeping $\Alg\{R,S,M\}$ fixed. The lattice
$\Lat(T|_M)$ will range over all ordered inverse limits in~\eqref{eq:seq}.

For $M\in\Lat T$, the lattice $\Lat(T|_M)$ is exactly the interval
$[0,M]$ in $\Lat T$. Extending projections on $M$ by zero on
$M^\perp$ identifies the two strong operator topologies. It therefore
suffices to place all the desired lattices in a single ordered
inverse limit as intervals with common bottom. We add two labels
that form a nonsplitting triple with the top of each such interval
at every finite level.

\begin{lemma}\label{lem:tree}
There is an ordered inverse limit $Y$ with two fixed labels $r,s$
and a family of labels $p_\gamma$, indexed by infinite binary
branches, such that every $X$ in \eqref{eq:seq} is order
homeomorphic to some $[0,p_\gamma]$. At every level the projections
of $r,s,p_\gamma$ are three distinct interior elements with pairwise
meet zero and pairwise join one.
\end{lemma}
\begin{proof}
We first encode all the inverse sequences by branches of a single
binary tree. For every finite lattice $D$ with $0\ne1$ fix a list
\[
 (E_1,\psi_1),(E_2,\psi_2),\ldots
\]
of all nontrivial finite lattices $E_j$ with a surjective monotone
map $\psi_j:E_j\to D$ preserving the endpoints, up to isomorphism
over $D$. Such a list is countable by encoding the order and the map
on a finite set of integers. Repetitions are allowed.

Label the root by the two-element chain and counter $1$. At a node
$v$ with lattice $D_v=D$ and counter $j$, label its left child by
$D$ with counter $j+1$ and its right child by $E_j$ with counter $1$.
The maps to the parent are the identity and $\psi_j$, respectively.
Write $\psi_v$ for this right-hand map. The left child uses the same
list as its parent. Thus a finite run of left steps followed by one
right step can implement any prescribed next map, with some identity
maps inserted.

At depth $l$ take the finite lattice $D(l)=\prod_{|v|=l}D_v$. Map the
next product onto it by the coordinate rule
\[
 (b_{l+1}(z))_v=z_{v0}\vee\psi_v(z_{v1}),
\]
where $v0,v1$ are the left and right children. This map is monotone
and preserves the endpoints. It is onto since we may put the
prescribed parent values on the left and zeros on the right.
Extend $D(l)$ to a finite lattice $\widetilde D(l)$ by adjoining a
new top and two atoms $r,s$ below it. Declare $r,s$ incomparable
with each other and with every positive element of $D(l)$.
Each such incomparable pair involving a new atom has meet zero
and join the new top. Extend the bonding maps by fixing all three
added labels. These maps satisfy the hypotheses in
\eqref{eq:seq}. Denote their inverse limit by $Y$ and the constant
paths with atom labels $r,s$ by the same letters.

For any branch $\gamma$ let $p_\gamma$ be the path with value at
level $l$ equal to the product vector which is top at the node of
$\gamma$ and zero elsewhere. These labels are compatible by the
coordinate rule and preservation of the endpoints. They are
strictly between zero and the new top. The interval
$[0,p_\gamma]$ in the inverse limit is exactly the inverse limit
along the branch. Indeed every off-branch coordinate must vanish,
and the coordinate rule on the branch reduces to the chosen
parent map. The identification is an order homeomorphism since both
directions are coordinatewise continuous.

Given any sequence in \eqref{eq:seq}, prepend the two-element
chain, using the map sending zero to zero and all positive elements
of $\Df_0$ to one. This does not change the ordered inverse limit.
Implement the successive maps along a branch, transporting each
map by the isomorphism chosen at the preceding level. Inserting the
identity steps does not change the limit either, since the repeated
coordinates are determined. This realizes every required $X$ as
one of the intervals $[0,p_\gamma]$.
Since $(p_\gamma)_l$ is a nonzero element of the product at each
level $l$, the added relations give the required meets and joins.
\end{proof}

\Needspace{15\baselineskip}
In the next theorem the interval $[0,M]$ may even be a two-element
chain. In that case $T|_M$ has no nontrivial invariant subspace,
although the three subspaces $R,S,M$ determine the entire algebra
$\Alg\Lat T$ of the ambient operator.

\begin{theorem}\label{thm:universal}
There is a single reflexive quasinilpotent strict contraction $T$
on $H$ and two fixed invariant subspaces $R,S$ with the following
property. For every ordered inverse limit $X$ in \eqref{eq:seq},
including every nontrivial finite lattice, there exists a proper
nonzero $M\in\Lat T$ such that $\Lat(T|_M)$ is order homeomorphic
to $X$ and
\[
 \Alg\{R,S,M\}=\Alg\Lat T=\Clc_T=\overline{\Cb[T]}^{\Wot}.
\]
The three subspaces have pairwise zero intersections and pairwise
dense sums. Every strict interval of $\Lat T$ has infinite dimension.
\end{theorem}
\begin{proof}
Apply Theorem~\ref{thm:realize}(1) once to the sequence of
Lemma~\ref{lem:tree}. Set $R=M_r$, $S=M_s$, and for a given $X$
choose the branch $\gamma$ from that lemma and set $M=M_{p_\gamma}$.
The triple is nonsplitting at every level by the pairwise meet and
join conditions. Indeed a positive element lies below at most one
member of the triple and a proper element lies above at most one.
Hence
\[
 \Clc_T\subseteq\Alg\Lat T\subseteq\Alg\{R,S,M\}=\Clc_T,
\]
where the first inclusion follows from Lemma~\ref{lem:orbit}.
Theorem~\ref{thm:realize} gives reflexivity and the WOT equality.
Any common lower bound for two of the labels must be zero in
every coordinate and any common upper bound must be one in every
coordinate. This proves the intersection and dense sum assertions
without assuming coordinatewise lattice operations. Finally use
the interval identification at the beginning of the section.
\end{proof}

If $X$ is splitting, the restriction $T|_M$ in
Theorem~\ref{thm:universal} cannot be reflexive. Indeed, the
interval $[0,M]$ inherits the infinite-dimensional gaps of $\Lat T$,
so Theorem~\ref{thm:obstruction} applies to the restriction.

\Needspace{12\baselineskip}
\section{Abelian KS-algebras with a prescribed space of atoms}\label{sec:atoms}

For the KS problem we need a height-two lattice in which any
three distinct atoms determine the same algebra. A proper reflexive
extension can then retain at most two of the atoms. We will use
this observation to prove maximality.

For infinite $\Sigma$, the meet operation is discontinuous at
each nonisolated atom. Thus the simultaneous conclusion of
Theorem~\ref{thm:hull} for topological lattices does not apply.
When $\Sigma$ is uncountable, the triples cannot all appear in
the countable list allowed by Theorem~\ref{thm:realize}(2).
Part~(1) applies to all triples at once. Finite clopen partitions
separate each triple at all sufficiently large levels, and the
level at which separation begins may depend on the triple.

\begin{lemma}\label{lem:partitions}
Given a compact metrizable zero-dimensional space $\Sigma$ with at
least three points, there is a sequence as in \eqref{eq:seq} whose
limit is the height-two lattice with atom space $\Sigma$ and
isolated endpoints. Every triple of distinct atoms projects to a
nonsplitting triple at all sufficiently large levels.
\end{lemma}
\begin{proof}
Choose successively refining finite clopen partitions with mesh
tending to zero, starting with at least three cells. These exist
by taking finite covers by small clopen sets and refining by all
membership patterns, separating three chosen points at the first
step. At each level use the height-two lattice with an atom for
each cell. Map each atom to the atom of the parent cell and fix
the endpoints. These surjections are monotone. A path meeting an
endpoint is constant, and the remaining paths correspond to nested
cells. By compactness and vanishing mesh their intersection is a
singleton, giving a homeomorphism with $\Sigma$. Distinct paths of
atoms are eventually distinct at every level and hence incomparable.
Thus their meet is zero and their join is the top. At all sufficiently
large levels the images of a fixed triple are three distinct atoms,
of which at most one dominates $p>0$ and at most one lies below
$q<1$. No $B(p,q)$ can cover the triple.
\end{proof}

\Needspace{12\baselineskip}
The next lemma explains why retaining at most two atoms forces
the diagonal of a reflexive extension to be nonscalar.

\begin{lemma}\label{lem:two}
If $P,Q$ are orthogonal projections on the infinite-dimensional
space $H$, their joint commutant contains a nonscalar operator.
\end{lemma}
\begin{proof}
If $P=0$, the projection $Q$ itself suffices unless it is scalar,
in which case any rank-one projection works. Assume $P\ne0$.
The operator $(P-Q)^2=P+Q-PQ-QP$ commutes with $P$ and $Q$
by multiplication. If it is nonscalar we are done.
If $(P-Q)^2=\lambda I$, compression to $\ran P$ gives
$PQP=(1-\lambda)P$. For $0\ne x\in\ran P$ the subspace
$\Span\{x,Qx\}$ is invariant under both $P,Q$ and hence reduces
both. Its orthogonal projection is nonscalar since $H$ is infinite
dimensional. This projection belongs to $\{P,Q\}'$.
\end{proof}

The idempotent $R_u$ constructed after Lemma~\ref{lem:rank} need
not be self-adjoint, so we must examine the diagonal separately.
For any family $\Cll$ of subspaces,
\[
 \Delta(\Alg\Cll)=\{P_M:M\in\Cll\}' ,
\]
since $A$ and $A^*$ both preserve $M$ precisely when $A$ commutes
with $P_M$.

If this commutant is nonscalar, the argument in Lemma~\ref{lem:diag}
gives a self-adjoint member $B$ whose quadratic form takes both
signs and constructs $|B|=(B^2)^{1/2}$ in the commutant.
The nonzero self-adjoint operators $|B|\pm B$ have product zero,
so their ranges are orthogonal. The projection onto
$\overline{\ran(|B|+B)}$ is therefore nontrivial and commutes
with every $P_M$ because this subspace reduces $P_M$. Thus, for
$E_i=P_{M_i}$ on our infinite-dimensional $H$, Lemma~\ref{lem:two}
ensures that $\Delta(\Alg\{M_1,M_2\})=\{E_1,E_2\}'$ contains a
nontrivial orthogonal projection.

\Needspace{14\baselineskip}
\begin{theorem}\label{thm:atoms}
For every compact metrizable zero-dimensional space $\Sigma$ with
at least three points, there is a reflexive quasinilpotent strict
contraction $T$ on $H$ such that
\[
 \Lat T=\{0,H\}\cup\{M_t:t\in\Sigma\},\qquad
 M_t\cap M_s=0,\quad\overline{M_t+M_s}=H\quad(t\ne s).
\]
The map $t\mapsto P_{M_t}$ is a homeomorphism onto the atoms in
SOT. The algebra
\[
 \Cla=\overline{\Cb[T]}^{\Wot}=\Clc_T=\Alg\Lat T
\]
is an abelian KS-algebra with scalar diagonal. Any three distinct
atoms determine $\Cla$, and two never suffice. In particular, the
reflexive hull of every three distinct atoms is the whole lattice.
\end{theorem}
\begin{proof}
Use Theorem~\ref{thm:realize}(1) for the sequence of
Lemma~\ref{lem:partitions}. It gives the stated invariant subspaces
and topology. For any distinct $a,b,c\in\Sigma$, the last assertion
of the lemma gives
\[
 \Alg\{M_a,M_b,M_c\}=\Clc_T .
\]
Since $\Clc_T\subseteq\Alg\Lat T$ by Lemma~\ref{lem:orbit}, the latter
algebra also equals $\Clc_T$. Theorem~\ref{thm:realize} now gives the
WOT equality, abelianness and scalar diagonal. For a pair $a,b$
use $B(a,b)$ and Lemma~\ref{lem:rank} to find an operator preserving
both subspaces and failing to preserve any specified third atom.
The equalities $T\in\Cla=\Alg\Lat T$ imply $\Lat\Cla=\Lat T$. Thus
$\Cla$ is reflexive, and the assertion about the hull follows as well.

It remains to prove maximality for the given diagonal.
Suppose a reflexive algebra $\Cld$ strictly contains $\Cla$.
Then $\Lat\Cld\subseteq\Lat T$ contains at most two atoms.
Indeed, if it contained three, the triple equality would give
$\Cld\subseteq\Cla$. Choose distinct $i,j$ with
$\Lat\Cld\subseteq\{0,M_i,M_j,H\}$ and let $P,Q$ be the
orthogonal projections onto $M_i,M_j$. By reflexivity,
$\Cld\cap\Cld^*$ contains $\{P,Q\}'$, since both an operator
commuting with $P,Q$ and its adjoint preserve $M_i,M_j$.
By Lemma~\ref{lem:two}, $\Delta(\Cld)$ is therefore
strictly larger than $\Cb I$. This proves the KS property.
\end{proof}

If $\Sigma$ has more than three points, any three atoms together
with $0,H$ form a double triangle whose reflexive hull is strictly
larger than that five-element lattice. When $\Sigma$ has three
points, the double triangle itself is reflexive.

Halmos~\cite[\S9, pp.~925--926]{Halmos} noted that all double
triangles known at the time were nonreflexive. As observed by
Tomar~\cite[Remark~8.3]{Tomar}, the finite-lattice construction
of Liu and Guo~\cite[p.~1, Corollary~2]{LG} gives a reflexive
double triangle. Indeed, every lattice of the form $\Lat T$ is
reflexive, since $T\in\Alg\Lat T$ implies $\Lat\Alg\Lat T=\Lat T$.
Liu and Guo make no claim about the reflexivity of their operator
$T$ and do not prove the identity $\Alg\Lat T=\overline{\Cb[T]}^{\Wot}$.

We now explain why reflexivity of the \emph{operator} gives the
KS property in the double triangle case. Suppose $T$ is reflexive
and $\Lat T=\{0,M_1,M_2,M_3,H\}$ is a double triangle. Put
$\Cla=\Alg\Lat T$. Since $\Lat T$ is finite, Lemma~\ref{lem:orbit}
and reflexivity give
\[
 \Clc_T\subseteq\Cla=\overline{\Cb[T]}^{\Wot}\subseteq\Clc_T .
\]
Every member of $\Cla$ therefore commutes with every polynomial
in $T$ and hence with every member of $\Cla$ by WOT continuity of
multiplication by a fixed operator. Also $\Lat\Cla=\Lat T$, so
$\Cla=\Alg\Lat\Cla$ is reflexive.

Suppose $F\in\Cla$ is an idempotent other than $0$ or $I$.
Since $F^2=F$ and $FT=TF$, the subspaces $\ran F=\ker(I-F)$
and $\ker F=\ran(I-F)$ are distinct nonzero proper members of
$\Lat T$. Relabel them as $M_1$ and $M_2$, respectively.
Both $F$ and $I-F$ preserve the third atom, so
\[
 F M_3\subseteq M_1\cap M_3=0,\qquad
 (I-F)M_3\subseteq M_2\cap M_3=0 .
\]
Adding the two restrictions gives $I|_{M_3}=0$, a contradiction.
Thus $\Cla$ has no nontrivial idempotents. In particular its
diagonal has no nontrivial orthogonal projections, so
$\Delta(\Cla)=\Cb I$ by the observation following Lemma~\ref{lem:two}.

Finally, let $\Cld$ be a reflexive algebra strictly containing
$\Cla$. Then $\Lat\Cld$ is a proper sublattice of $\Lat\Cla$,
since equality would imply $\Cld=\Cla$ by reflexivity. At most
two atoms remain. After relabeling,
\[
 \Lat\Cld\subseteq\{0,M_1,M_2,H\},\qquad
 \Alg\{M_1,M_2\}\subseteq\Alg\Lat\Cld=\Cld .
\]
Writing $E_i=P_{M_i}$, we obtain $\{E_1,E_2\}'\subseteq\Delta(\Cld)$.
The nontrivial orthogonal projection in this commutant makes
$\Delta(\Cld)$ strictly larger than $\Cb I$. This proves that
$\Cla$ is maximal among reflexive algebras with its diagonal,
and hence is an abelian KS-algebra.

\Needspace{14\baselineskip}
\begin{corollary}\label{thm:triangle}
There is a quasinilpotent strict contraction $T$ on $H$ for which
\[
 \Lat T=\{0,M_1,M_2,M_3,H\},\qquad
 M_i\cap M_j=0,\quad\overline{M_i+M_j}=H\quad(i\ne j),
\]
and
\[
 \Alg\{M_1,M_2,M_3\}=\overline{\Cb[T]}^{\Wot}=\Clc_T .
\]
This is an abelian KS-algebra with scalar diagonal. In particular
$T$ is reflexive.
\end{corollary}
\begin{proof}
Take the three-point discrete space in Theorem~\ref{thm:atoms}.
Its three singleton sets give the three atoms in that construction.
\end{proof}

\begingroup
\small
\Needspace{30\baselineskip}

\endgroup
\end{document}